\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,tabularx,enumitem,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{link}{HTML}{1F4E79}
\usepackage[colorlinks,allcolors=link,bookmarksopen=false]{hyperref}
\hypersetup{
  pdftitle={Off-Policy Evaluation Adapts to the Dimension of Reward Forecasts},
  pdfauthor={Ryan Saklad}
}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}

\DeclareMathOperator{\TV}{TV}
\newcommand{\one}{\mathbf 1}

\newcommand{\AAa}{\mathcal A}
\newcommand{\OO}{\mathcal O}
\newcommand{\eps}{\varepsilon}
\newcommand{\E}{\mathbb E}

\newcommand{\pr}{\mathbb P}
\setlist{itemsep=2pt,topsep=4pt,parsep=1pt}
\title{\vspace{-1.8em}Off-Policy Evaluation Adapts to\\the Dimension of Reward Forecasts}
\author{Ryan Saklad}
\date{}

\begin{document}
\maketitle

\begin{abstract}
How long a log is needed to learn what a new policy would earn in the long run? We observe one trajectory of a system whose state may be hidden. A different policy chose the actions, perhaps knowing more than was recorded, and the log shows the probability of each action taken. The cost is governed by the forecast dimension \(b\), the affine dimension of the expected reward sequences over starting states. It can be one even for an arbitrarily large invertible transition matrix. Let the influence of the starting state shrink by a factor \(\alpha<1\) per step under the new policy, and let \(\lambda\ge2\) bound the conditional second moment of the ratio of action probabilities. For small errors \(\eps\) at confidence \(2/3\), the shortest sufficient log has length of order \((1-\alpha)^{-4b}\lambda^{2b+1}/\eps^2\), up to factors depending on \(b\). One estimate, computed by linear programs, attains this without knowing \(b\), and without the logarithm that adaptation often costs. For a confidence interval with \(2/3\) coverage through dimension \(K\), the optimal worst-case expected length over dimensions at most \(b\le K\) on long logs of length \(T\) has order \((1-\alpha)^{-(b+K)}\lambda^{(b+K+1)/2}/\sqrt T\), up to factors depending on \(K\). Two linear programs attain this rate. For \(b<K\) the interval can be much longer than the estimation error. Under stationary sampling by a memoryless contracting logger, one estimate also adapts to the unknown bound on the ratio of stationary masses. An interval cannot generally do so.
\end{abstract}

\section{How long must the useful stretches be?}\label{sec:intro}

A system has been run under one policy, and its log is all we have. What would another policy earn in the long run? Each step of the log shows an observation, the action taken, the probability with which it was chosen, and a reward. The state of the system may be hidden, and whoever chose the actions may have seen more than was recorded.

Parts of the log look as if the new policy had produced them. Take a stretch of \(k+1\) steps and multiply its last reward by the ratios of the two policies' action probabilities along the way. On average this gives what the new policy would earn \(k\) steps after the start of the stretch. Long stretches are expensive, because the ratios multiply. If the new policy requires an action that was taken with probability \(1/10\), every further step makes a suitable stretch ten times rarer. How long must the stretches be?

One might expect the answer to grow with the number of states. It need not. Under the new policy, let the system keep its current state with probability \(\alpha\) and otherwise draw a fresh state from a fixed law \(p\). Give the states different expected rewards \(g_i\). The transition matrix is invertible and can have a million rows. Yet the expected reward \(k\) steps after a start in state~\(i\) is
\[
                 p g+\alpha^k(g_i-p g).
\]
Every difference between two forecasts is a multiple of the same geometric sequence. Stretches of at most three steps then suffice to estimate the long-run mean \(p g\), however many states there are and however close \(\alpha\) is to one.

In general the answer depends on the dimension of the space spanned by the differences of reward forecasts. We call it the forecast dimension \(b\). It is one in this example. Stretches of at most \(2b+1\) steps suffice, and their cost cannot be avoided in the worst case. Let \(\lambda\ge2\) bound the conditional second moment of the probability ratios, which is ten above, and let \(\alpha\) bound the share of the starting state's influence that survives a step, as in the example. For small errors \(\eps\) the shortest sufficient log has length of order
\[
                 (1-\alpha)^{-4b}\lambda^{2b+1}/\eps^2,
\]
up to factors depending on \(b\) (Theorem~\ref{thm:main}). One estimate attains this length without being told \(b\). The dynamics, the reward laws, the initial state and the number of states are unknown. Only the chain of the new policy has to forget its start.

The next example shows why shorter stretches can fail. Its two systems have forecast dimension one and different long-run values. From a fresh start they give identical reward laws under every fixed schedule with at most two consecutive offers.

\begin{example}[Two shops]\label{ex:shops}
A shop can offer or pause. Acceptance earns one unit and brings a new customer. Refusal earns zero and the customer stays. A pause earns zero and brings a new customer. The customer's kind is hidden. Conditional on kind, successive refusals have a fixed probability until departure. Consider two distributions of that probability among new arrivals.
\[
\begin{array}{c|rrrr}
 \text{Refusal probability} &0&1/5&3/5&4/5\\\hline
 \text{Shop I} &1/3&0&2/3&0\\
 \text{Shop II}&0&2/3&0&1/3
\end{array}
\]
In both shops a fresh customer refuses the first offer with probability \(2/5\) and the first two with probability \(6/25\). Three refusals have respective probabilities \(18/125\) and \(22/125\). Start fresh and fix the offer schedule independently of the shop's randomness. If the schedule has no three consecutive offers, the two shops give identical reward laws. Indeed one and two refusals determine each such block law, since acceptance renews the customer. Under continuous offers, the mean numbers of offers per customer are \(2\) and \(5/2\), averaging the reciprocal acceptance probabilities over arrivals. One acceptance per customer gives long-run values \(1/2\) and \(2/5\). Under independent offers with probability \(\delta\), the chance of any distinguishing triple in \(T\) steps is at most \(T\delta^3\).
\end{example}

Both shops have two states and different immediate rewards by kind, so each has forecast dimension one. The two laws of the refusal probability agree in their first two moments and sit on unequally spaced points. On equally spaced points such a pair is given by the number of ones among three fair bits, conditioned to be even or to be odd \cite[Example~82]{which}. Runs of three offers reveal the difference between the shops, but many are needed if each run carries little information. Our lower bound combines moment-matched customer lifetimes with a weak reward signal and accounts for the full law of each run.

An estimate that adapts to the unknown dimension does not say how accurate it is. For that the analyst needs a confidence interval. Suppose it must cover the value whenever the dimension is at most \(K\). It then has to guard against models of dimension \(K\) that imitate simpler ones, so it stays long even when the true dimension \(b\) is small. We determine the best expected length (Theorem~\ref{thm:honest}). On long logs it has the order of the error that the estimate would have if the dimension were \((b+K)/2\), halfway between the truth and the cap.

\paragraph{What was known.}
Hu and Wager \cite[Sections 2--4 and 6]{hu} developed partial-history importance weighting for a continuing partially observed process and asked how a bound on the hidden alphabet changes the rate. Two CausalSmith studies, made with the framework of Tan and Syrgkanis \cite{system}, take up this question. The four-state study \cite[Theorems~1--2]{csbinary} obtains a parametric rate from seven moments. The growing-state research record \cite{csgrowing} takes a hidden-state cap \(h\ge3\) and a joint-state cap \(s=2h\) and bounds the difference of two long-run means by the differences of \(2s-1\) moments, through a pair of polynomials \cite[Lemma~2]{csgrowing}. We use this argument. For a supplied cap at most logarithmic in \(T\), the record selects among a constant, a partial-history estimate and an exhaustive grid fit \cite[Theorem~1]{csgrowing}. The resulting mean squared error is at most a constant times
\[
        \bigl(\Lambda\{(1+\alpha)/(1-\alpha)\}^2\bigr)^{2(s-1)}/T ,
\]
where \(\Lambda\) bounds the action ratios themselves. The recorded state and the action are binary, the log is stationary, the logging rule depends only on the recorded state and contracts, and the ratio of stationary masses is bounded. The constant can depend on these bounds and on \(\alpha\), but not on \(s\) or \(T\). At \(b=s-1\), the dependence on \(s\) matches Theorem~\ref{thm:main}(a) with \(\Lambda\) in place of \(\lambda\) and one factor of \(\Lambda\) absorbed in the constant. The lower bound \cite[Theorem~2]{csgrowing} adds to \(1/T\) the largest of the terms \(\Lambda^j/T\) truncated at \((1-1/C)^2\alpha^{2j}\) for \(1\le j\le\lfloor s/4\rfloor-1\), taking zero for an empty range. Here \(C>1\) bounds the ratio of stationary masses. The record leaves the gap open. The archived runs \cite{csbinary,csgrowing} also propose comparing recurrence orders and adapting to effective dimension.

\paragraph{What is new.}
We measure the cost by the dimension of the reward forecasts instead of the number of states. One estimate attains the resulting bound at every dimension, and a matching lower bound shows that both powers are right for small errors (Theorem~\ref{thm:main}). The log need not be stationary, the logger may use its whole past, and action costs enter through a second moment. A linear program with signed weights replaces the grid fit. We compute its worst-case loss exactly (Theorem~\ref{thm:lp} and Proposition~\ref{prop:sharp}).

That an estimate can adapt where an interval cannot is known in curve estimation \cite{low97,cailow}, \cite[Section~1.1]{gw} and in sparse regression \cite{caiguo}. We find the size of the gap for evaluation from a log. The gap persists when the log is stationary and the two policies visit the states with comparable frequencies. An estimate then profits from close frequencies without being told how close they are. Whether this is possible was left open in \cite{csoverlap}, and our answer holds at bounded forecast dimension. An interval needs a bound on the frequencies (Theorem~\ref{thm:density}).

Recorded labels shorten the stretches when the number of states is bounded. For exact laws this saving is due to Gilbert \cite{gilbert}. We show that it also sets the cost of one log, with a stability constant that does not depend on the conditioning of the models (Theorem~\ref{thm:labels} and Lemma~\ref{lem:words}).

The method returns only the value. The four-state study also asks for a stable stochastic matrix that certifiably fits the moments \cite[Definition~6 and Remark~1]{csbinary}. We do not address that problem.

\section{Model and main bounds}\label{sec:model}

A finite set \(\mathcal S\) of states has a deterministic observation map \(o:\mathcal S\to\OO\). The observation and action sets \(\OO,\AAa\) are finite. For an integer \(T\ge1\), fix a filtration \((\mathcal F_t)_{0\le t\le T}\). At step \(t\) the state \(S_t\) and the logger's conditional action probabilities \(p_t(a)\) are measurable with respect to a pre-action history \(\mathcal F_t\). This history may contain past outcomes, the true state and private information used by the logger. The action \(A_t\) has conditional law \(p_t\). Given \(\mathcal F_t,A_t\), a time-homogeneous kernel \(Q_{S_t,A_t}\) generates \((Y_t,S_{t+1})\) with \(Y_t\in[0,1]\). Reward and next state can be dependent. The history at \(t+1\) contains the action and reward. The analyst sees
\[
             (O_t,A_t,p_t(A_t),Y_t)_{0\le t<T},
             \qquad O_t=o(S_t).
\]
The initial distribution is arbitrary.

The target is a known stochastic policy \(a\mapsto \tau(a\mid O_t)\). For its transition matrix \(P\) and centered reward vector \(g\), write
\[
 P_{ij}=\sum_a\tau(a\mid o(i))\,Q_{ia}([0,1],j),\qquad
 g_i=\sum_a\tau(a\mid o(i))\,\E_{Q_{ia}}Y-\tfrac12 .
\]
We assume that any two rows of \(P\) are within \(\alpha\) of each other in total variation, which bounds the Dobrushin ergodicity coefficient of \(P\) \cite{dob}:
\begin{equation}\label{eq:contraction}
     \max_{i,j}\TV(P_{i\cdot},P_{j\cdot})\le\alpha,
     \qquad 0<\alpha<1,\qquad H=(1-\alpha)^{-1}.
\end{equation}
Total variation is half the \(\ell_1\) distance. Decomposing a zero-mass signed row into its positive and negative parts shows that multiplying by \(P\) contracts its \(\ell_1\) norm by \(\alpha\). Thus the probability simplex has a unique fixed law \(\pi\), and from any initial law the target's expected time-average reward converges to
\[
                           \theta=\tfrac12+\pi g.
\]
When \(p_t(a)=0\) we require \(\tau(a\mid O_t)=0\) almost surely. Set \(0/0=0\). The conditional cost assumption is
\begin{equation}\label{eq:cost}
 R_t=\frac{\tau(A_t\mid O_t)}{p_t(A_t)},\qquad
 \E[R_t^2\mid\mathcal F_t]
   =\sum_a p_t(a)\left(\frac{\tau(a\mid O_t)}{p_t(a)}\right)^2
   \le \lambda \quad\text{almost surely}.
\end{equation}
Then \(\E[R_t\mid\mathcal F_t]=1\) and \(\lambda\ge1\). The bounds \(\alpha,\lambda\) are supplied. The actual pre-action probabilities in \eqref{eq:cost} matter. A fitted probability given a smaller history need not satisfy the change of law used below.

\begin{definition}[Forecast dimension]\label{def:rank}
Write \(f_i=((P^k g)_i)_{k\ge0}\). The forecast dimension is
\[
 d(P,g)=\dim\operatorname{span}\{f_i-f_j:i,j\in\mathcal S\}.
\]
It is unchanged by adding a constant reward and is at most \(|\mathcal S|-1\). Equivalently this is the dimension of the image of the linear map taking a zero-mass row \(u\) to the sequence \((u P^k g)_{k\ge0}\). The image has the same dimension over the reals and after complexification.
\end{definition}

Only one target matrix and one reward vector enter the definition. The space is related to the Krylov spaces used for value-directed compression by Poupart and Boutilier \cite[Sections 2.3 and 3.1]{poup}. Precisely, \(d(P,g)+1\) is the dimension of the smallest \(P\)-invariant space that contains \(g\) and the constant vector. If a constant is added to the reward so that the long-run mean is not zero, it is also the degree of the minimal polynomial of the pair \((P,g)\). Yuan et al.\ \cite[Definition~2 and Remark~5]{yuanauto} use this degree, for the transposed matrix and one observed node in place of the reward, to count the observations needed for finite-time consensus. Singh, James and Rudary \cite[Section~3]{singh} measure a controlled system by the rank of a matrix with histories as rows and tests as columns. The forecast dimension is the analogue for one policy, with starting states as rows and expected rewards as entries, after one row is subtracted from the others. Revealing the state through observations, learning its transition law and minimizing the number of states in a realization are separate questions.

\begin{example}[Refresh]\label{ex:refresh}
For any law \(p\) the matrix \(P=\alpha I+(1-\alpha)\one p\) satisfies \eqref{eq:contraction}. It preserves total mass and multiplies every zero-mass row by \(\alpha\), so it is invertible. All its forecast contrasts are multiples of \((\alpha^k)_{k\ge0}\), with at least one nonzero contrast whenever \(g\) is nonconstant. This proves the claim in the introduction.
\end{example}

Throughout, accuracy \(\eps\) means a probability at most \(1/3\) of absolute error greater than \(\eps\). The upper bounds hold uniformly for the indicated class with the policy supplied. A worst-case converse already applies for fixed observation and action sets and a prescribed target.

\begin{theorem}[Sharp powers for a costly target]\label{thm:main}
Let \(b\ge0\) be an integer, \(\lambda\ge2\) and \(0<\eps<1/2\).
\begin{enumerate}[label=(\alph*)]
\item A single estimator, independent of \(b,\eps,|\mathcal S|\), attains accuracy \(\eps\) whenever \(d(P,g)\le b\) and
\begin{equation}\label{eq:far}
               T\ \ge\ 96(2H-1)^{4b}\lambda^{2b+1}/\eps^2 .
\end{equation}
If the bound \(b\) is supplied, \(12\) suffices in place of \(96\).
\item For some \(\eps_0(b,\alpha)>0\), every estimator attaining this accuracy uniformly over the class with \(d(P,g)\le b\) for \(0<\eps\le\eps_0(b,\alpha)\) must have
\begin{equation}\label{eq:lb}
               T\ \ge\ \frac{H^{4b}}{20000}\,
                      \left(\frac{\lambda}{15}\right)^{2b+1}\frac1{\eps^2}.
\end{equation}
This holds even if there are at most \(b+1\) states, a constant observation, two actions, a deterministic target, and a known independent logging coin choosing that target action with probability \(1/\lambda\).
\end{enumerate}
\end{theorem}

Taking \(b=s-1\) gives both bounds for the class with at most \(s\) states, including every joint value of the recorded and hidden parts. Taking \(b=0\) gives the usual one-step cost. The ratio of the displayed upper and lower bounds is bounded by an exponential function of \(b\) alone, and the accuracy threshold in the converse can shrink with \(b\) or with a change in \(\alpha\). In particular the bounds do not determine the entire rate surface for increasing dimension.

We prove the upper bound in Sections~\ref{sec:lp}--\ref{sec:adapt} and the converse in Section~\ref{sec:shops}. Theorem~\ref{thm:risk} bounds the expected squared error of a fixed fit. Corollary~\ref{cor:mse} uses five collections of fits to adapt also in mean square. Both adaptive guarantees use the unknown dimension to describe accuracy. An analyst who needs an interval has to certify accuracy from the data. Section~\ref{sec:honest} shows, for long logs, what coverage costs up to factors depending only on a prescribed cap.

\section{How to extrapolate from noisy forecasts}\label{sec:lp}

Fix an initial law \(\nu\) and an integer spacing \(r\ge1\). We want the limit \(x\) from a prefix of the sequence
\[
   m_j=\nu P^{jr}g,\qquad x=\pi g,\qquad
   A_r=\frac{1+\alpha^r}{1-\alpha^r},\qquad B_a=A_r^a .
\]
In particular \(A_1=2H-1\). The law \(\nu\) will later be random. Every assertion in this section holds for every such law.

\subsection{Signed averages that remove the transient part}

\begin{lemma}\label{lem:cert}
If \(d(P,g)\le b\), there are real numbers \(v_0,\ldots,v_b\) such that
\[
  \sum_i v_i=1,\qquad \sum_i |v_i|\le B_b,\qquad
  \sum_{i=0}^b v_i m_{i+j}=x\quad\text{for every }j\ge0.
\]
The coefficients can be chosen independently of \(\nu\).
\end{lemma}
\begin{proof}
On zero-mass rows, right multiplication by \(P\) has spectrum in the closed disk of radius \(\alpha\) by \eqref{eq:contraction}. For example the real operator norms of its powers are at most \(\alpha^k\), and separating real and imaginary parts gives a bound \(2\alpha^k\) on the complexification. Apply this to any complex eigenvector and take \(k\)-th roots.

Map a zero-mass row \(u\) to \((uP^{jr}g)_{j\ge0}\). This map intertwines multiplication by \(P^r\) with the left shift on the image. The latter has dimension at most \(b\), by restricting all forecasts to the indicated coordinates. Its spectrum is contained in that of multiplication by \(P^r\) on zero-mass rows, since the shift is the induced operator on a quotient. Hence its characteristic polynomial \(q\) has roots of modulus at most \(\alpha^r\), with multiplicities included. Use \(q=1\) in dimension zero.

Take the coefficients of \(q(z)/q(1)\) and pad with zeros. Their absolute sum is at most
\[
      \prod_{\zeta:q(\zeta)=0}\frac{1+|\zeta|}{|1-\zeta|}\le B_b .
\]
They sum to one. By Cayley--Hamilton the polynomial annihilates the sequence corresponding to \(u=\nu-\pi\), which is \(m_j-x\).
\end{proof}

For two models of dimensions at most \(b,b'\), with possibly different initial laws, these coefficients give
\[
           x-x'=\sum_{i,j}v_i v'_j(m_{i+j}-m'_{i+j}) .
\]
The polynomial \(q(z)/q(1)\) and the bound on its coefficients are standard in the analysis of the Shanks transformation \cite[Theorem~3.1, (3.4)--(3.5)]{sidi}. Here one set of coefficients serves every initial law and every shift. Using all zero-mass rows instead of their forecast image recovers the pair-polynomial argument of \cite{csbinary,csgrowing}. It defines a Lipschitz function on realizable lists. A theorem of McShane \cite{mcshane} extends that function to arbitrary data, but the formula would require optimizing over the possible models. We next obtain an explicit extension that tolerates more errors when the chosen order is too large.

\subsection{A linear program}

The Shanks transformation \cite{shanks,brez} seeks normalized coefficients giving the same extrapolation on each successive shift. In exact data these equations can be singular. Sidi \cite[equations (1.6)--(1.7)]{sidi} emphasizes the absolute sum of the coefficients in the stability analysis of extrapolation. Constrained extrapolation also appears in acceleration of iterative algorithms \cite{scieur,barre}, where bounds on coefficient norms control the effect of perturbations. Barr\'e, Taylor and d'Aspremont \cite[Algorithm~1]{barre} minimize a residual under the two constraints on the coefficients used below. For signals in Gaussian noise, among them solutions of an unknown linear recurrence, Juditsky and Nemirovski \cite{jn}, Harchaoui et al.\ \cite[Section~3]{harchaoui} and Ostrovskii \cite{ostrovskii} fit a filter by convex optimization under an \(\ell_1\) bound on its Fourier transform. The analysis in \cite{jn,harchaoui} compares it with an unknown good filter by exchanging the order of two averages, and the second half of the proof below uses the same exchange. Here we put a price on the failure of the shifted estimates to coincide. The coefficient budget also serves as the penalty, which lets the true coefficients bound both sides of the objective.

Given \(z=(z_0,\ldots,z_{2a})\) and \(B\ge1\), define
\begin{equation}\label{eq:program}
\begin{aligned}
 F_{a,B}(z)=\sup_{u,c,t}\quad & c-Bt\\
 \text{subject to}\quad&
      \sum_{i=0}^a u_i=1,\quad\sum_{i=0}^a |u_i|\le B,\quad t\ge0,\\
 &\left|\sum_{i=0}^a u_i z_{i+j}-c\right|\le t\qquad (0\le j\le a).
\end{aligned}
\end{equation}
All variables are real. Introducing upper bounds for \(|u_i|\) gives a linear program with \(O(a+1)\) variables and constraints.

\begin{theorem}[Stability with unused entries]\label{thm:lp}
The program is feasible and bounded above. On arbitrary inputs it satisfies
\begin{equation}\label{eq:stable}
    |F_{a,B}(z)-F_{a,B}(z')|\le B^2\|z-z'\|_\infty.
\end{equation}
If \(d(P,g)\le b\le a\), then
\begin{equation}\label{eq:prefix}
    |F_{a,B_a}(z)-x|\le B_a B_b
              \max_{0\le j\le a+b}|z_j-m_j|.
\end{equation}
There is no restriction on the remaining \(a-b\) entries. We will sometimes use the weaker bound with \(B_a^2\), which does not require knowing \(b\) to specify the multiplier.
\end{theorem}
\begin{proof}
Concentrate \(u\) on the first row, choose \(c=0\) and \(t=\|z\|_\infty\). Conversely the first column gives \(c-Bt\le B\|z\|_\infty\). To move any feasible solution from \(z\) to \(z'\), increase its tolerance by \(B\|z-z'\|_\infty\). The loss in objective is at most \(B^2\|z-z'\|_\infty\). Exchange the data sets to prove \eqref{eq:stable}.

Write \(D\) for the maximum in \eqref{eq:prefix}. Pad the coefficients \(v\) of Lemma~\ref{lem:cert} to length \(a+1\). Taking \(u=v,c=x,t=B_bD\) is feasible because only the first \(b+1\) rows are used. This gives the lower bound \(x-B_a B_bD\). For the opposite direction use \(v\) on the \emph{columns}. For any feasible triple,
\[
  c-B_a t\ \le\ \sum_{j=0}^b v_j\sum_{i=0}^a u_i z_{i+j}
       \ \le\ \sum_{i=0}^a u_i x+B_a B_b D\ =\ x+B_a B_bD .
\]
The second inequality uses the identity for \(m_{i+j}\) and absolute values for the errors. Taking the supremum completes the proof.
\end{proof}

\paragraph{A family with prescribed decay rates.}
For \(d\ge0\) and \(z_1,\dots,z_d\in(0,\alpha)\), choose a strictly positive law \(\pi\) on \(0,\dots,d\) with \(\pi_0>\alpha\). Write \(e_i\) for the point mass on state \(i\), and \(D_i=e_i-e_0\) for \(i>0\). Set
\[
        P_0=\pi-\sum_{i=1}^d\pi_i z_iD_i,\qquad
        P_i=P_0+z_iD_i\quad(1\le i\le d).
\]
Every row sums to one. The entries of \(P_0\) away from zero are \(\pi_i(1-z_i)>0\), and its zeroth entry is at least \(\pi_0>\alpha\), so every row is strictly positive. The distance between rows \(i\ne j\) is \(\max(z_i,z_j)\) in total variation, setting \(z_0=0\). We have \(\pi P=\pi\) and \(D_iP=z_iD_i\). Thus for a starting law \(\nu=(1-p)\pi+p e_0\), \(0<p\le1\), and any column \(a\),
\begin{equation}\label{eq:modes}
                \nu P^j a=\pi a-p\sum_{i=1}^d\pi_i(a_i-a_0)z_i^j .
\end{equation}
To prescribe a constant coefficient \(c_*\) and transient coefficients \(c_i\), take \(a_0=c_*+\sum_i c_i/p\), \(a_i=a_0-c_i/(p\pi_i)\). This elementary construction concerns specific transition matrices. For the broader question of possible eigenvalues at a given stationary law, see Kirkland \cite{kirkland}.
\begin{proposition}[Exact worst-case amplification]\label{prop:sharp}
Let \(0\le b\le a\) be integers. Compare two models of dimensions at most \(b\) and \(a\), respectively. The smallest constant \(L\) such that
\[
              |x-x'|\le L\max_{0\le j\le a+b}|m_j-m'_j|
\]
for all such pairs is \(B_a B_b\). This holds already with \(b+1\) and \(a+1\) states and strictly positive transition matrices. Consequently the factor in \eqref{eq:prefix} is sharp, and for \(a=b\) the least Lipschitz constant of \(m\mapsto x\) on feasible lists is \(B_b^2\).
\end{proposition}
\begin{proof}
Apply \eqref{eq:prefix} to the first model with \(z\) the list of the second. The program is exact on the second model by the same bound at \(b=a\). Constant lists suffice to attain the bound for \(a=b=0\). Otherwise put \(n=a+b\), choose \(n\) distinct numbers \(z_i\) in \((0,\alpha)\), and solve the nonsingular Vandermonde system
\[
    c_0+\sum_{i=1}^{n} c_i z_i^{rj}=(-1)^j,\qquad 0\le j\le n .
\]
These coefficients evaluate polynomials of degree at most \(n\) at \(-1\) by interpolation from \(1,z_1^r,\ldots,z_n^r\). Applying the identity to \(\prod_i[(t-z_i^r)/(1-z_i^r)]\) yields
\[
                 c_0=(-1)^n\prod_i (1+z_i^r)/(1-z_i^r) .
\]

Use \eqref{eq:modes} with \(p=1\), the first \(b\) decay rates in one chain and the remaining \(a\) in the other. In the first chain prescribe constant \(c_0\) and the corresponding coefficients \(c_i\). In the second prescribe constant zero and coefficients \(-c_i\). Multiply both score columns by a common sufficiently small \(\eta>0\) so they lie in \([-1/2,1/2]\). These are valid deterministic centered rewards, even with one action. The two lists differ by \(\eta(-1)^j\) through index \(n\), and the stationary means differ in absolute value by \(\eta|c_0|\). Letting all \(z_i\) approach \(\alpha\) proves the lower bound. The two dimensions can be taken exactly \(b,a\). Indeed choose the nodes sufficiently close that \(|c_0|>B_{n-1}\). If the actual dimensions summed to less than \(n\), the upper bound just proved at those dimensions, applied to the shorter prefix, would contradict this inequality.
\end{proof}

That \(a+b+1\) consecutive forecasts suffice for this comparison is classical. The first differences of a forecast in dimension at most \(b\) satisfy a linear recurrence of order \(b\), and two sequences with recurrences of orders \(b\) and \(a\) that agree at \(a+b\) consecutive places agree at all later ones \cite[Theorem~1]{massey}. Massey's proof exchanges a double sum of the form shown after Lemma~\ref{lem:cert}. The same count is known for weighted automata. Automata with \(b\) and \(a\) states are equivalent if they agree on all words of length at most \(a+b-1\) \cite[Theorem~2.3]{kiefernotes}, and first differences are the case of one letter. The proposition adds the exact loss at this count, already for strictly positive chains. It concerns exact lists from arbitrary initial laws, and its scaling \(\eta\) can approach zero. It does not give the trajectory length needed under the dependent noise of an actual log.

\begin{corollary}[Fewest prescribed lags]\label{cor:lagcount}
Let \(n=a+b\). Consider pairs with respective dimension bounds \(b,a\) as in Proposition~\ref{prop:sharp}. The fewest lags one can prescribe so that equal forecasts imply equal stationary values for every pair is \(n+1\). Any arithmetic progression \(0,r,\dots,nr\) with integer \(r\ge1\) suffices. For any set \(\mathcal T\subset\{0,1,\dots\}\) of at most \(n\) lags, there are two models with strictly positive transitions whose stationary values differ and whose exact centered means agree \emph{precisely} at the lags in \(\mathcal T\).
\end{corollary}
\begin{proof}
The upper bound follows from Proposition~\ref{prop:sharp}. For the lower bound we split a product of linear factors into two sparse polynomials, as Ben-Or and Tiwari \cite[Section~7]{bt} do to show that a nonadaptive rule needs \(2t\) evaluations of a polynomial with \(t\) terms. More generally, nonsingularity of the generalized Vandermonde matrix at distinct positive nodes is classical \cite[Proposition~5]{zippel}. Choose \(0<\beta<\alpha\) and form the polynomial
\[
  F(u)=\prod_{t\in\mathcal T}(u-\beta^t)=\sum_{i=0}^{n}c_i u^i.
\]
Use \eqref{eq:modes} with decay rates \(\beta,\ldots,\beta^n\) split into groups of sizes \(b,a\). As in Proposition~\ref{prop:sharp}, prescribe the coefficients \(c_i\) in the difference of the two forecasts, up to a common positive scale \(\eta\). At lag \(j\) the difference is \(\eta F(\beta^j)\), which vanishes exactly for \(j\in\mathcal T\). At stationarity the difference is \(\eta F(0)\ne0\).
\end{proof}

The lags are prescribed in advance here, and the construction may depend on the chosen set \(\mathcal T\). Now allow each lag to depend on earlier replies. Supply \(\alpha\) and a cap \(a\) on the unknown dimension \(b\). For exact recovery uniformly over this class, the optimal worst-case count at dimension \(b\) with zero error is still \(a+b+1\). With any allowed error probability \(0<\delta<1\), a randomized rule uses at most \(\min\{2b+2,2a+1\}\) distinct lags \cite[Theorem~2]{exactlags}.

\section{From one log to an estimate with unknown dimension}\label{sec:adapt}

\subsection{Overlapping windows}

Use the same \(n\) starting positions for all moments. For \(n+jr\le T\) compute
\begin{equation}\label{eq:window}
   \widehat m_j=\frac1n\sum_{t=0}^{n-1} X_{t,j},\qquad
   X_{t,j}=\left(\prod_{h=0}^{jr} R_{t+h}\right)(Y_{t+jr}-\tfrac12).
\end{equation}
These are partial-history weights as in \cite{hu,csbinary,csgrowing}. The comparison law \(\nu\) is the empirical distribution of \(S_0,\ldots,S_{n-1}\) in this very log. It can be random, entirely unobserved and far from stationary. Its use makes the same extrapolation identities valid for every sample path.

\begin{lemma}[Window error]\label{lem:window}
For \(k=jr\) the mean square of \(\widehat m_j-m_j\) is at most \(c_j\lambda^{k+1}/n\), where
\[
    c_j=\begin{cases}
      1,&\lambda\ge2,\\
      jr+1,&1\le\lambda<2 .
    \end{cases}
\]
\end{lemma}
\begin{proof}
Write \(X_t=X_{t,j}\), \(x_t=(P^k g)(S_t)\). Backward conditioning gives \(\E[X_t\mid\mathcal F_t]=x_t\), because weighting with each ratio changes that conditional action law to the target. Consequently \(\widehat m_j-m_j=n^{-1}\sum_t(X_t-x_t)\). Residuals separated by more than \(k\) steps are uncorrelated. The individual second moments are at most \(\E X_t^2\le\lambda^{k+1}/4\) by \eqref{eq:cost}. For \(1\le h\le k\) and \(t+h<n\),
\[
 \E[(X_t-x_t)(X_{t+h}-x_{t+h})]
  =\E[X_t X_{t+h}]-\E[X_t x_{t+h}]
  \le \tfrac14(\lambda^{k+1-h}+1).
\]
Indeed the first product contains \(k+1-h\) squared ratios. After bounding both centered rewards by \(1/2\) in absolute value, condition backwards using \eqref{eq:cost} for double occurrences and conditional mean one for single occurrences. Only single occurrences are needed in the second product. Summing gives
\[
 n\,\E[(\widehat m_j-m_j)^2]
  \le \tfrac14\left(\lambda^{k+1}+2\sum_{h=1}^k(\lambda^{k+1-h}+1)\right)
  \le (k+1)\lambda^{k+1}.
\]
For \(\lambda\ge2\) use \(\sum_{h=1}^k\lambda^{k+1-h}\le\lambda^{k+1}\) and \(2k\le\lambda^{k+1}\) in the middle expression.
\end{proof}

\begin{theorem}[Fixed-order squared error]\label{thm:risk}
For \(a\ge b\ge d(P,g)\), \(r,n\ge1\), and \(n+2ar\le T\), the measurable estimator
\[
       Z_a=\tfrac12+F_{a,B_a}(\widehat m_0,\ldots,\widehat m_{2a})
\]
satisfies
\begin{equation}\label{eq:risk}
       \E[(Z_a-\theta)^2]\le
           \frac{B_a^2 B_b^2}{n}\sum_{j=0}^{a+b}c_j\lambda^{jr+1}.
\end{equation}
\end{theorem}
\begin{proof}
Measurability follows from \eqref{eq:stable}. Apply \eqref{eq:prefix} with the empirical law, bound the squared maximum by the sum of squares and apply Lemma~\ref{lem:window}. Since \(B_b\le B_a\), the weaker bound with \(B_a^4\) also holds. We use the two different factors to control mean square after adapting.
\end{proof}

For a known bound \(b\) and \(\lambda\ge2\), take \(a=b\), \(r=1\), \(n=T-2b\). The length in Theorem~\ref{thm:main}(a) with constant \(12\) ensures \(n\ge T/2\). The sum in \eqref{eq:risk} is at most \(2\lambda^{2b+1}\). Markov's inequality for squared error proves the fixed-order assertion.

\subsection{A single estimate across orders}

Comparisons on nested scales are classical in adaptive estimation \cite{lepski}. Su, Srinath and Krishnamurthy \cite{su} intersect intervals to select among off-policy estimators. Hu and Wager \cite[Section 4]{hu} use comparisons to choose history length. The CausalSmith research records \cite{csbinary,csgrowing} suggest comparing recurrence orders for the bounded-state problem. Such a choice often costs a logarithm in mean square. For convex classes in Gaussian noise, Cai and Low \cite[Section~3, Case~2, and Theorem~4]{cailow05} show that it is free when the modulus of continuity between two classes is of smaller order than that of the larger class. The bound \eqref{eq:risk} shows the same pattern. When the order \(a\) exceeds the true dimension \(b\), its leading term is the geometric mean of the leading terms for \(a\) and for \(b\), because the sum stops at \(a+b\) instead of \(2a\). The failure probabilities are then summable over \(a\), and a fixed multiplier in each radius suffices.

Take \(K\ge0\), \(r,n\ge1\) with \(n+2Kr\le T\). Compute \(Z_a\) for \(0\le a\le K\) and set
\[
   M=\max\{2,\lambda^r\},\qquad
   E_a=\sqrt{\frac{12 B_a^4 c_{2a}\lambda M^{2a}}{n}} .
\]
For each \(i\), take the smallest upper endpoint \(Z_j+E_j\) over \(j\ge i\) and subtract \(2E_i\). Report the largest of these numbers,
\begin{equation}\label{eq:suffix}
       \widehat\theta=\max_{0\le i\le K}\;\min_{i\le j\le K}
                      (Z_j+E_j-2E_i).
\end{equation}
It takes a single backward pass to combine the fits.

\begin{theorem}[Adaptation at any spacing]\label{thm:adapt}
If \(d(P,g)\le b\le K\), then \(\pr(|\widehat\theta-\theta|>2E_b)\le 1/3\).
\end{theorem}
\begin{proof}
For \(a\ge b\), \(\sum_{j=0}^{a+b}c_j\lambda^{jr+1}\le2c_{2a}\lambda M^{a+b}\). Thus
\begin{equation}\label{eq:oversize}
 \pr(|Z_a-\theta|>E_a)\le \tfrac16 M^{b-a}\le\tfrac16\,2^{b-a}.
\end{equation}
With probability at least \(2/3\), all \(Z_a\) for \(a\ge b\) are within their radii. On that event \(i=b\) in \eqref{eq:suffix} gives at least \(\theta-2E_b\). For any \(i\le b\), using \(j=b\) gives an upper bound \(\theta+2E_b\). For any \(i>b\), using \(j=i\) gives at most \(\theta\).
\end{proof}

\paragraph{Proof of Theorem~\ref{thm:main}(a), unknown dimension.}
Take \(r=1\), \(K=\lfloor T/4\rfloor\) and \(n=T-2K\ge T/2\). By \eqref{eq:far}, \(b\le K\) and \(4E_b^2\le96(2H-1)^{4b}\lambda^{2b+1}/T\le\eps^2\). Apply Theorem~\ref{thm:adapt}. \qed

\paragraph{Computation.}
For guarantees with radius below \(1/2\) one may reduce \(K\) after choosing \(n\), to the last \(a\) with \(2E_a<1/2\). If none qualifies return \(1/2\). The proof still covers every \(b\) with the indicated guarantee. Since \(E_a^2\ge12\cdot 2^{2a}/T\), at most \(1+\lfloor(\log_2 T)/2\rfloor\) orders remain. Prefix products of the nonzero ratios and prefix counts of zeros allow each product in \eqref{eq:window} to be computed in constant arithmetic operations, so all the inputs take \(O(T\log T)\) such operations. With rational data and supplied rational bounds, the programs have rational coefficients of polynomial bit length in the input for \(r\le T\). Each can be solved in polynomial time \cite{khachiyan}. The offsets in \eqref{eq:suffix} only require comparisons of numbers with a fixed number of square roots per pair, decidable by sign tests and squaring. This reduction concerns fixed confidence. The mean-square proof below uses the full list, still of polynomial size. These are exact arithmetic claims. A floating-point implementation near \(\alpha=1\) would need its own error analysis.

\subsection{Adaptation in mean square}

A bound at one confidence level permits rare large errors. The product of the two factors in \eqref{eq:risk} lets us control those errors too.

\begin{corollary}[One estimate for all dimensions]\label{cor:mse}
For \(\lambda\ge2\), one measurable estimate \(\widetilde\theta\) satisfies, for every \(T\ge1\) and \(b\ge d(P,g)\),
\begin{equation}\label{eq:adaptive-risk}
   \E[(\widetilde\theta-\theta)^2]\le
      \min\left\{1,\frac{3024\,(2H-1)^{4b}\lambda^{2b+1}}{T}\right\}.
\end{equation}
For fixed \(b,\alpha,\lambda\), the minimax mean squared error over \(d(P,g)\le b\) has order \(H^{4b}\lambda^{2b+1}/T\) for sufficiently large \(T\), with comparison factors depending only on \(b\).
\end{corollary}
\begin{proof}
Put \(m=\lfloor T/5\rfloor\). Return \(1/2\) for \(m=0\). Otherwise apply \eqref{eq:suffix} to each of five consecutive blocks of \(m\) rows with \(r=1\), \(K=\lfloor m/4\rfloor\) and \(n=m-2K\). Ignore the remaining rows. Take the median of these five reports and clip it to \([0,1]\). Median amplification is classical \cite[Sections 2.3.2 and 4.1]{devroye}. See also Karayel's formalization for independent repetitions \cite{karayel}. Zhu et al.\ \cite[Section 4.1]{roam} apply medians to off-policy fits on independent groups of trajectories. Our blocks all come from the same trajectory.

First suppose \(m\ge1\) and \(b\le K\). For one block put \(u=(2H-1)^2\lambda\ge2\). By \eqref{eq:risk}, at orders \(b\le a\le K\),
\[
 E_a=\sqrt{12\lambda/n}\,u^a,\qquad
 \E[(Z_a-\theta)^2]\le 2\lambda u^{a+b}/n=E_a E_b/6.
\]
Take \(t\ge2E_b\) and set \(c=t-2E_b\). When \(|Z_a-\theta|\le E_a+c\) for every \(b\le a\le K\), the comparisons in Theorem~\ref{thm:adapt} give error at most \(2E_b+c=t\). Indeed \(i=b\) gives the lower bound, while \(j=b\) for \(i\le b\) and \(j=i\) otherwise give the upper bound. Since \(E_{a+1}\ge2E_a\),
\[
 \frac{E_a}{(E_a+c)^2}
 \le 2\left(\frac{1}{E_a+c}-\frac{1}{E_{a+1}+c}\right).
\]
Thus Markov's inequality and a telescoping sum give
\begin{equation}\label{eq:weak-tail}
 \pr(|\widehat\theta-\theta|>t)
 \le \frac{E_b}{6}\sum_{a=b}^K\frac{E_a}{(E_a+c)^2}
 \le \frac{E_b}{3(t-E_b)}\le\frac{2E_b}{3t}.
\end{equation}

This bound survives conditioning on any positive-probability event \(A\) in the filtration at the start of the block. Restrict the law to \(A\), normalize and shift the time indices to the start of the block. The one-step equations still hold because intersecting a pre-action event with \(A\) gives another pre-action event. The cost bound survives absolute continuity, the target is unchanged and the start may be arbitrary. The bound on the intersection with \(A\) is trivial if \(A\) has probability zero.

Any earlier block report is measurable by the start of a later block. Applying the conditional bound successively, any specified three errors exceed \(t\) together with probability at most \((2E_b/(3t))^3\). The median requires at least three such errors and clipping cannot hurt. Hence \(X=|\widetilde\theta-\theta|\) has tail at most \(10(2E_b/(3t))^3\). When the truncation of \(X^2\) increases from \(t^2\) to \(4t^2\), its expectation increases by at most \(3t^2\pr(X>t)\le9E_b^3/t\). Summing at \(t=2E_b,4E_b,\ldots\) gives \(\E X^2\le4E_b^2+9E_b^2\le14E_b^2\). Now \(T\le5m+4\le9m\) and \(n\ge m/2\), giving \eqref{eq:adaptive-risk}.

If \(m\ge1\) and \(b>K\), then \(T<20b\) and \(\lambda u^{2b}\ge b\). In this case and for \(T<5\) the unit bound suffices. For the converse let \(L=H^{4b}(\lambda/15)^{2b+1}/20000\) and \(\eps^2=L/(2T)\). For large \(T\) this accuracy is below the threshold of Theorem~\ref{thm:main}(b), which Section~\ref{sec:shops} proves without using this corollary. Any estimator with uniform risk at most \(\eps^2/3\) would satisfy the accuracy requirement by Markov's inequality, implying \(T\ge2T\).
\end{proof}

\section{Why shorter runs cannot suffice}\label{sec:shops}

We prove Theorem~\ref{thm:main}(b). The construction uses three ideas with distinct precedents. A rare action can hide a long run, as in Hu and Wager \cite[Section 3]{hu} and the capped reset construction of \cite{csgrowing}. The first \(2s-2\) positive-order moments of a mixing distribution need not identify its \(s\) atoms \cite[Theorem 6.2]{rabani2014}; below we construct such laws directly using alternating binomial weights. At \(s=2\) they are the even and odd laws described after Example~\ref{ex:shops}. We put these atoms on customer refusal probabilities. To capture the price of long memory we need both the change in the \emph{renewal rate} and a bound on the information in \emph{all} recorded rewards.

\subsection{Two customer populations}

Set \(s=b+1\), \(n=2s-1\) and \(\delta=1/\lambda\le1/2\). Each of two shops follows Example~\ref{ex:shops}, except that the recorded reward is a fair coin unless an offer is accepted. On acceptance it is one with probability \(1/2+v\), where \(0<v\le1/32\). Given the acceptance events these coins are independent. The customer kind is the state. A pause or acceptance draws a fresh customer, and a refusal keeps the current one. The log starts fresh and offers independently with probability \(\delta\). The target always offers.

Take \(x_i=\alpha-\ell+i\ell/n\) for \(0\le i\le n\), where \(\ell=\alpha(1-\alpha)/s\). A kind \(i\) customer refuses with probability \(x_i\). In the first shop fresh kinds are the even indices and in the second the odd indices, each with probability \(\binom ni/4^{s-1}\) within its parity class. Each shop has \(s\) states, hence dimension at most \(b\). All target rows contain at least \(1-\alpha\) times the fresh law.

Write \(M_j,M'_j\) for the probabilities of \(j\) refusals in a row by a fresh customer. Primes denote the second shop. For their generating series,
\begin{equation}\label{eq:samemoments}
 M'(z)-M(z)
  =\frac{1}{4^{s-1}}\sum_{i=0}^n \frac{(-1)^{i+1}\binom ni}{1-x_i z}
  =\frac{\omega z^n}{\prod_{i=0}^n(1-x_i z)},\qquad
   \omega=\frac{n!}{4^{s-1}}(\ell/n)^n .
\end{equation}
Indeed the alternating \(n\)-th difference vanishes on powers below \(n\) and gives \(n!(\ell/n)^n\) at power \(n\), as \(n\) is odd. The common numerator has degree at most \(n\).

\subsection{The gap after renewal}

Let \(u_k\) be the probability that the \(k\)-th continuous offer is accepted, starting fresh, with \(u_0=1\). The probabilities of the first acceptance at \(j\ge1\) are \(M_{j-1}-M_j\). Renewal gives
\[
  U(z)=\sum_{k\ge0}u_k z^k
       =\frac{1}{1-\sum_{j\ge1}(M_{j-1}-M_j)z^j}
       =\frac{1}{(1-z)M(z)} .
\]
Write \(M(z)=N(z)/\prod_{i\ {\rm even}}(1-x_i z)\). The polynomial \(t^{s-1}N(1/t)\) is a positive mixture of the products \(\prod_{j\ne i,\ j\ {\rm even}}(t-x_j)\). At consecutive even-indexed nodes its signs alternate. Thus \(N(z)=\prod_{k=1}^{s-1}(1-\mu_k z)\) with \(\alpha-\ell<\mu_k<\alpha\). The second shop gives another \(s-1\) such numbers. Using \eqref{eq:samemoments},
\[
        U(z)-U'(z)=\frac{\omega z^n}{(1-z)\prod_{k=1}^{2s-2}(1-\mu_k z)} .
\]
Consequently \(e_k=u_k-u'_k=0\) for \(k<n\), while \(0\le e_k\le\omega\binom{k-1}{n-1}\) for \(k\ge n\), by replacing every \(\mu_k\) by one in the nonnegative expansion. Summing the coefficients of the product without the factor \((1-z)^{-1}\) gives
\begin{equation}\label{eq:gap}
 D=\lim_{k\to\infty} e_k
   =\frac{\omega}{\prod_{k=1}^{2s-2}(1-\mu_k)}
   \ge \omega H^{2s-2}/\mathrm e^2 ,
\end{equation}
since each \(1-\mu_k\le(1-\alpha)(1+1/s)\). The target values differ by \(vD\). In particular the first \(2b\) consecutive scalar moments from arbitrary starting laws cannot in general determine the stationary mean. These laws start at renewal. Questions about minimal windows under a stationary logging law \cite{csbinary} require additional care.

\subsection{Information in a whole run}

Pauses divide the log into independent blocks, each including its terminating pause. A block has \(m\) offers with probability \((1-\delta)\delta^m\). The pause reward has the same independent fair law in both shops. Given \(m\), let \(F,F'\) be the densities of the \(m\) offer rewards \(y_1,\ldots,y_m\) relative to independent fair coins, and set \(\sigma_i=2y_i-1\). Expanding over the random locations of acceptances gives
\[
 F(y)=\sum_{B\subseteq\{1,\ldots,m\}} (2v)^{|B|}p_B\prod_{i\in B}\sigma_i,\qquad
 p_B=\prod_{g\in G(B)}u_g ,
\]
where \(G(B)\) lists the successive gaps from \(0\) through the ordered elements of \(B\), with repetitions. Indeed \(p_B\) is the probability of acceptance at every index in \(B\), by renewal. Since \(|p_B-p'_B|\le\sum_{g\in G(B)} e_g\), Cauchy--Schwarz and \(|B|\le2^{|B|-1}\) imply
\[
\begin{aligned}
 \E_0[(F-F')^2]
   &=\sum_B(4v^2)^{|B|}(p_B-p'_B)^2\\
   &\le \tfrac12\sum_B (8v^2)^{|B|}\sum_{g\in G(B)} e_g^2
    \ \le\ 4v^2\sum_{g=n}^m(1+8v^2)^{2(m-g)}e_g^2 .
\end{aligned}
\]
The equality is orthogonality of Walsh characters under fair coins. To see the last bound, put \(x=8v^2\) and \(d=m-g\). A marked gap \(g\) from zero contributes \(x(1+x)^d\) to the weighted count. A positive start contributes \(d x^2(1+x)^{d-1}\) in total. Their sum is at most \(x(1+x)^{2d}\) by \((1+x)^d\ge1+dx\).

Since \(F'\ge(1-2v)^m\), the conditional relative entropy is bounded by the chi-squared divergence, at most \((1-2v)^{-m}\E_0[(F-F')^2]\). Put \(q=\delta/(1-2v)\le 8/15\). Averaging over \(m\), the relative entropy per block is at most
\[
\begin{aligned}
 \frac{4v^2}{1-q(1+8v^2)^2}\sum_{g\ge n} q^g e_g^2
 &\le 9v^2\omega^2 q^n
       \left(\sum_{g\ge n}\binom{g-1}{n-1}q^{(g-n)/2}\right)^2\\
 &= 9v^2\omega^2\left(\frac{q}{(1-\sqrt q)^2}\right)^n
 \le 9v^2\omega^2(15\delta)^n .
\end{aligned}
\]
The numerical bounds follow from \(v\le1/32\), \(q/\delta\le16/15\) and \(q\le8/15\).

\paragraph{Testing.}
Choose \(v=3\eps/D\) for \(0<\eps\le D/96\). A uniformly successful estimator distinguishes the two shops with both errors at most \(1/3\), since the values differ by \(3\eps\). Total variation between the log laws is therefore at least \(1/3\) and relative entropy at least \(2/9\) by Pinsker's inequality. This holds also for randomized estimates by data processing. The first \(T\) complete blocks determine a log of length \(T\). Hence
\[
 \frac29\le 9T v^2\omega^2(15\delta)^n
 \le 81T\eps^2\,\mathrm e^4 H^{-4b}(15\delta)^{2b+1}.
\]
Since \(729\,\mathrm e^4/2\le20000\), this proves \eqref{eq:lb}. \qed

\section{What confidence intervals can certify}\label{sec:honest}

Can the data also tell us how accurate the adaptive estimate is? Suppose an interval must cover the value at every dimension up to a cap \(K\), and the actual dimension is \(b\le K\). The smallest worst-case expected length then has exponents governed by the sum \(b+K\), even at \(b=0\), when all states have the same mean reward.

Call a random interval \(I\) \emph{honest at cap \(K\)} if it covers \(\theta\) with probability at least \(2/3\) on every model with \(d(P,g)\le K\). Procedures may use the target, \(T,\alpha,\lambda,K\) and independent randomization. Write \(\mathcal M_b\) for the class of experiments in Section~\ref{sec:model} with \(d(P,g)\le b\) and the specified bounds \(\alpha,\lambda\), and \(|I|\) for interval length.

Low \cite{low97} bounded the expected length at one distribution of an interval that has to cover over a whole family, and Cai and Low \cite{cailow} built a theory of adaptation on this distinction. For convex classes in Gaussian noise, the least expected length over the smaller class has the order of the modulus of continuity between the two classes \cite[Theorem~1 and Remark~2]{cailow}. Cai and Guo \cite[(2.3)]{caiguo} study this length for nested sparsity classes in linear regression, which are not convex. One term in their bound is the geometric mean of the scales for the two classes \cite[Theorem~8]{caiguo}, as in the theorem below. Our classes are not convex either, and the noise comes from a dependent log. This section determines how large the gap between estimate and interval is in the present experiment.

Zhu \cite[Theorem 3]{zhu} establishes an obstruction to adapting interval length to the number of latent factors in a matrix estimation problem. In off-policy evaluation, high-confidence bounds have been studied, for example, by Thomas, Theocharous and Ghavamzadeh \cite{thomas}. Liao, Klasnja and Murphy \cite[Section 5]{liao} and Kallus and Uehara \cite[Section 5]{kallus} develop asymptotic inference for off-policy values in their respective experiments. Shi et al.\ \cite[equation (6)]{shici} construct a Wald interval using independent trajectories in a confounded model. The CausalSmith studies ask for honest intervals across regular and rank-deficient four-state models \cite{csbinary}, under a growing cap on the hidden states \cite{csgrowing}, and after the data have selected a history length under stationary overlap \cite[companion record]{csoverlap}. We fix a cap on the dimension of reward forecasts, on which the constants may depend, and allow arbitrary starts and unbounded ratios of stationary masses. Section~\ref{sec:density} then adds stationary overlap. A growing cap and the selection of a history length without a bound on the dimension are different problems.

\begin{theorem}[Honest length across dimensions]\label{thm:honest}
Let \(\lambda\ge2\) and let \(K\ge0\) be an integer. For \(0\le b\le K\) set
\[
             R_{b,K}(T)=H^{b+K}\lambda^{(b+K+1)/2}/\sqrt T .
\]
\begin{enumerate}[label=(\alph*)]
\item One interval honest at cap \(K\) satisfies, for every \(T\ge1\) and simultaneously for every \(b\le K\),
\[
             \sup_{\mathcal M_b}\E |I|\le \min\{1,C_K R_{b,K}(T)\} .
\]
\item Every interval honest at cap \(K\) satisfies, for every \(T\ge1\) and every \(b\le K\),
\begin{equation}\label{eq:honest-lower}
             \sup_{\mathcal M_b}\E |I|\ge \min\{c_{K,\alpha},\,c_K R_{b,K}(T)\} .
\end{equation}
For \(T\ge T_0(K,\alpha,\lambda)\) the left side is at least \(c_K R_{b,K}(T)\). These bounds already hold with one observation symbol, two actions, a common deterministic target, and an independent logging coin with offer probability \(1/\lambda\).
\end{enumerate}
The positive constants \(c_K,C_K\) depend only on \(K\), and \(c_{K,\alpha}>0\) depends only on \(K\) and \(\alpha\).
\end{theorem}

The scale \(R_{b,K}\) is the geometric mean of \(R_{b,b}\) and \(R_{K,K}\), and \(R_{b,b}\) is the scale of point estimation in Theorem~\ref{thm:main}. For \(b<K\) the interval is longer than that by the factor \((H\sqrt\lambda)^{K-b}\). This compares large-\(T\) scales. The factor can grow without bound as the overlap worsens or the memory lengthens, and the threshold \(T_0\) can grow too. On shorter logs the lower bound levels off at a constant that depends on \(K\) and \(\alpha\). The five-block estimate in Corollary~\ref{cor:mse} adapts in mean square. It cannot generally certify its own dimension-specific precision.

\subsection{Two linear programs}

Optimizing over a feasible set to bound a policy value has several precedents. Feng et al.\ \cite[Section 4]{feng} constrain a kernel Bellman statistic. Jiang and Huang \cite{jianghuang} use minimax bounds with value functions and importance weights. CoinDICE \cite{coindice} uses generalized empirical likelihood. Here the variables are signed coefficients acting on a sequence of estimated mean rewards. Giving each column its own tolerance will let a small dimension shorten the interval without a rank test.

\begin{proof}[Upper bound in Theorem~\ref{thm:honest}]
For \(T<4K\) use \([0,1]\), since \(2^{K+1}\ge4K\) for \(K\ge1\). Otherwise take \(N=T-2K\ge T/2\) common starts and unit spacing in \eqref{eq:window}. Write \(D_K=\sqrt{3(2K+1)}\). Minimize and maximize \(c\) subject to
\begin{equation}\label{eq:ci}
\begin{gathered}
  |c|\le\tfrac12,\qquad
  \sum_{i=0}^K u_i=1,\qquad \sum_{i=0}^K|u_i|\le B_K,\\
  \left|\sum_{i=0}^K u_i\widehat m_{i+j}-c\right|
        \le B_K D_K \sqrt{\lambda^{K+j+1}/N}
                         \qquad(0\le j\le K).
\end{gathered}
\end{equation}
Use the range of \(c+1/2\) as the interval, or the singleton \(\{1/2\}\) if infeasible. The variables range over a fixed compact set. The constraints have closed graph in the data and the variables, so projections imposing \(c\ge t\) or \(c\le t\) are closed for every fixed \(t\). This gives measurable endpoints and a measurable rule on infeasibility.

Lemma~\ref{lem:window} and a union bound give probability at least \(2/3\) to
\[
        |\widehat m_j-m_j|\le D_K\sqrt{\lambda^{j+1}/N}
                     \qquad(0\le j\le2K).
\]
On this event the true coefficients in Lemma~\ref{lem:cert} at bound \(K\) make \(c=x=\theta-1/2\) feasible. This proves coverage.

To bound length, work on \emph{every} sample path under a model in \(\mathcal M_b\). Write \(v\) for the certificate at bound \(b\). Apply \(v\) to the first \(b+1\) columns of any feasible solution in \eqref{eq:ci}. Since \(\sum_{j=0}^b v_j m_{i+j}=x\), we obtain
\[
 |c-x|\le B_b B_K\left(D_K\sqrt{\lambda^{K+b+1}/N}
           +\max_{0\le j\le K+b}|\widehat m_j-m_j|\right).
\]
Thus the length is at most twice the right side even if coverage fails. The expected maximum is at most \(\sqrt{2\lambda^{K+b+1}/N}\), by summing mean squares. Use \(B_b B_K=(2H-1)^{b+K}\) and \(b\le K\) to finish.

For rational data and supplied rational bounds, the programs can be made rational by rounding each positive column tolerance up to a power of two by comparing squares. This changes it by a factor of less than two and preserves both claims with a larger constant.
\end{proof}

\subsection{Two different dimensions with many common moments}

The parity mixtures in Section~\ref{sec:shops} have equal numbers of states. We need the first model to accommodate fewer directions than the second, potentially none. We construct two chains in which a small part of the transition law is marked. On a mark the state is refreshed, so the expansion of the reward law used earlier still applies. We can vary the mark probabilities while keeping the marginal transition matrix fixed.

\begin{lemma}[Marked refreshes]\label{lem:marks}
Let \(n=b+K\). There are two offer processes on \(b+1\) and \(K+1\) states respectively, with transitions satisfying \eqref{eq:contraction}. Each has a fresh law \(\nu\) and a hidden mark on some transitions, with the next state drawn from \(\nu\) whenever a mark occurs. For the probabilities \(u_j,u'_j\) of a mark on offer \(j\ge1\) under continuous offers from the respective fresh laws,
\begin{equation}\label{eq:markseries}
  \sum_{j\ge1}(u_j-u'_j)z^j
       =\frac{\kappa z^{n+1}}{(1-z)\prod_{i=1}^n(1-\zeta_i z)}
\end{equation}
for some \(\kappa>0\) and \(\max(0,2\alpha-1)<\zeta_i<\alpha\). These parameters depend only on \(b,K,\alpha\).
\end{lemma}
\begin{proof}
Choose \(n\) distinct numbers \(\zeta_i\) in the stated interval and split them into groups of sizes \(b,K\). Use \eqref{eq:modes} with these decay rates on the respective state spaces. Take \(p=1\) for the moment. For mark probabilities \(a\) use the subkernel \(a\nu\) for marked transitions and \(P-a\nu\) for the rest. Both are nonnegative in a neighborhood of \(a=a_*\one\) for a common \(a_*>0\) smaller than half the smallest entry of either transition matrix. The unconditional transition is \(P\). After \(j\) previous offers, the mark probability is \(\nu P^j a\). By \eqref{eq:modes} its constant and transient coefficients can vary independently near \((a_*,0,\ldots,0)\).

The rational function \(z^n/[(1-z)\prod_i(1-\zeta_i z)]\) is proper with distinct simple poles. Decompose it into multiples of \(1/(1-z)\) and \(1/(1-\zeta_i z)\). At nodes \(x_0=1,x_i=\zeta_i\), the coefficient of \(1/(1-x_i z)\) is \(\prod_{\ell\ne i}(x_i-x_\ell)^{-1}\). The coefficient identity here is Sylvester's formula for divided differences of monomials. See Bhatnagar~\cite[Eq.~(1.1) and Section~2]{bhatsylvester} for the partial fraction argument and Chu~\cite[Lemma~3]{chualternant} for the divided difference form.

In the first model add \(\kappa\) times the constant-mode coefficient to \(a_*\), and set its transient coefficients to \(\kappa\) times those in its group. In the second leave the constant at \(a_*\) and use the negatives of the scaled transient coefficients in its group. All changes are feasible for sufficiently small \(\kappa>0\). The difference of the two expansions, with one factor of \(z\) for indexing offers from one, is \eqref{eq:markseries}. Empty groups, including \(n=0\), use the same formula.
\end{proof}

\begin{proof}[Lower bound in Theorem~\ref{thm:honest}]
Start each model fresh. Pauses refresh independently. Offers use the marked kernel of Lemma~\ref{lem:marks}. Give an independent fair reward except on a mark, where the reward is Bernoulli with mean \(1/2+v\). Neither states nor marks are observed. These rules define the required joint kernels for reward and next state. Both logs show precisely the same kinds of records, including the common coin probabilities. Their forecast dimensions are at most \(b\) and \(K\) by the state counts. Even the nominal state count may be equalized by adding \(K-b\) unreachable copies of one state in the first model. Each copy has the same label and kernel as the original, with all transitions still into the original state set. The added forecasts are duplicates and the row distances are unchanged.

By \eqref{eq:markseries} the mark probability differences vanish for \(j<n+1\) and are bounded by \(\kappa\binom{j-1}{n}\) thereafter. Their limit is \(\kappa/\prod_i(1-\zeta_i)\ge\kappa(H/2)^n\). The values therefore differ by at least \(v\kappa(H/2)^n\). A marked transition redraws the state from the fresh law regardless of all past outcomes. Thus the probability that every time in a set is marked is the product over its successive gaps used in Section~\ref{sec:shops}. The same calculation with \(n+1\) in place of the first distinguishing offer and \(\kappa\) in place of \(\omega\) bounds log relative entropy by
\[
                    10T v^2\kappa^2(15/\lambda)^{n+1}.
\]
Take
\begin{equation}\label{eq:signal}
          v=\min\left\{\frac1{100},\
                   \frac{(\lambda/15)^{(n+1)/2}}{20\kappa\sqrt T}\right\}.
\end{equation}
For every \(T\) the relative entropy is then at most \(1/40\le1/36\), hence total variation is at most \(1/6\).

Under the first model the interval covers its own value with probability at least \(2/3\). By transfer from the second it covers the other value with probability at least \(2/3-1/6\). It covers both with probability at least \(1/6\), including for randomized intervals. This is the two-point argument of Cai and Low \cite[Proposition~1 and Theorem~1]{cailow}, applied to the law of the whole log. Hence under this member of \(\mathcal M_b\),
\[
 \E |I|\ \ge\ \frac{v\kappa}{6}\left(\frac H2\right)^{n}
       =\min\left\{\frac{\kappa}{600}\left(\frac H2\right)^{n},\
             \frac{R_{b,K}(T)}{120\cdot2^n\,15^{(n+1)/2}}\right\} .
\]
Here \(\kappa=\kappa_b\) depends only on \(b,K,\alpha\). Taking the least of each coefficient over \(0\le b\le K\) proves \eqref{eq:honest-lower}. The second term is the smaller one once \(T\ge25(\lambda/15)^{n+1}/\kappa_b^2\). So one can take \(T_0=\max_{0\le b\le K}25(\lambda/15)^{b+K+1}/\kappa_b^2\), which involves no unknown feature of the model.
\end{proof}

\subsection{Stationary logs with comparable state frequencies}\label{sec:density}

The preceding lower bounds allow arbitrary starts. What if the log has been running long enough to be stationary, and no state becomes much more frequent under the target? This is the latent stationary overlap question of Hu and Wager \cite[Section 3]{hu} and CausalSmith \cite{csoverlap}. In a model without a fixed bound on cardinality, the latter study obtains a risk surface uniform in the density cap \(C\), with an amplitude \(q_C=1-1/C\) and constants depending on mixing and policy overlap. The growing-state study \cite{csgrowing} asks how a cardinality bound changes that surface. The depth selection in the stationary-overlap study uses \(C\) as input, and the study leaves open whether an estimate can do without it and whether this costs a logarithm \cite[Sections~1 and~6]{csoverlap}. At bounded forecast dimension Theorem~\ref{thm:density} gives one estimate that serves every \(C\) without a logarithm. The four-state construction \cite{csbinary} obtains an upper bound without a stationary density assumption, with a constant that can depend on action cost. Here we hold forecast dimension and contraction fixed and track both \(C\) and the action cost.

Restrict \(\mathcal M_b\) to memoryless logging policies with induced transition matrix \(B\) of row contraction at most \(\alpha\), started at the stationary law \(\mu\) of \(B\). Require the target stationary law to satisfy \(\pi_i\le C\mu_i\) for every state. Write \(\mathcal M_b(C)\) for this restricted class. The interval may use the finite bound \(C\ge1\). The states and stationary laws remain unknown.

\begin{theorem}[Stationary overlap]\label{thm:density}
For integers \(0\le b\le K\), \(T\ge1\), and bounds \(\lambda\ge2\), \(C\ge1\), the minimax expected length on \(\mathcal M_b(C)\) under \(2/3\) coverage on \(\mathcal M_K(C)\) is comparable to
\begin{equation}\label{eq:density}
  D_{b,K}=\min\left\{1,\sqrt{\lambda/T}
                  +\min\left\{q_C,\sqrt{\lambda^{b+K+1}/T}\right\}\right\}.
\end{equation}
One interval attains the length bounds simultaneously for the given \(K,C\). The minimax root mean square error on \(\mathcal M_b(C)\) is comparable to \(D_{b,b}\). The single estimate from Corollary~\ref{cor:mse} attains these risk bounds simultaneously without \(C\), \(K\) or \(b\) as input. Length constants depend only on \(K,\alpha\), and risk constants only on \(b,\alpha\).
\end{theorem}

\begin{proof}
The one-step upper bound adapts the stationary bias and covariance arguments of CausalSmith~\cite[Lemmas~12--14 and~34]{csoverlap} for partial-history importance weighting. We use their window of length one with centered rewards. Our logger can use the full state and any finite action set. The second-moment bound in~\eqref{eq:cost} controls the diagonal term. For disjoint times the absolute first moment of the importance-weighted reward suffices.

The report \(1/2+T^{-1}\sum_{t<T}W_t\) with \(W_t=R_t(Y_t-1/2)\) has absolute bias at most \(q_C\). Indeed \(\E W_t=\mu g\) and \(\mu\) dominates \((1-q_C)\pi\), while the range of \(g\) has length at most one. Its variance is at most
\[
                         (\lambda/4+H)/T .
\]
To see this, \(\E W_t^2\le\lambda/4\), \(\E|W_t|\le1/2\), and the conditional mean of \(W_{t+h}\) given \(\mathcal F_{t+1}\) for \(h\ge1\) is \((B^{h-1}g)(S_{t+1})\). Its range has length at most \(\alpha^{h-1}\), so the absolute covariance is at most \(\alpha^{h-1}/2\).

Intersect the interval about this one-step estimate of radius \(q_C+\sqrt{6(\lambda/4+H)/T}\) with the interval from \eqref{eq:ci}, using \(\sqrt{6(2K+1)}\) for \(D_K\) and \([0,1]\) when \(T<4K\). If disjoint, use the nearest endpoint of the interval in \eqref{eq:ci} as a singleton. The two failure probabilities are each at most \(1/6\). The expected length is bounded by either component bound, yielding \eqref{eq:density}.

\paragraph{Point estimation with neither bound supplied.}
The estimator in Corollary~\ref{cor:mse} needs no modification. In fact the upper bound only needs a contracting memoryless logger with invariant law \(\mu\), arbitrary initial law and
\begin{equation}\label{eq:forecast-bias}
          \sup_{j\ge0} |\mu P^j g-(\theta-1/2)|\le\rho .
\end{equation}
Here \(\rho\ge0\) and \(g\) is the centered score. The density hypothesis implies \eqref{eq:forecast-bias} with \(\rho=q_C\), since each \(P^j g\) takes values in \([-1/2,1/2]\) and \(\pi P^j=\pi\). We show that
\begin{equation}\label{eq:density-point}
  \sqrt{\E(\widetilde\theta-\theta)^2}
   \le 1000\,H A^{2b}
     \min\left\{1,\sqrt{\lambda/T}+
       \min\{\rho,\sqrt{\lambda^{2b+1}/T}\}\right\},
       \qquad A=2H-1 .
\end{equation}

The unit bound is automatic. For \(T<5\), the sampling term alone suffices. When \(\rho\ge\sqrt{\lambda^{2b+1}/T}\), use \eqref{eq:adaptive-risk}. In the remaining case \(T\ge5\) and \(\rho\le\sqrt{\lambda^{2b+1}/T}\). Use the block notation \(m,n,E_a\) from Corollary~\ref{cor:mse}. In particular \(\rho\le E_b\), whether or not the order \(b\) is fitted.

Consider one block under any initial law. Write \(f_j=P^jg\) and \(X_s=f_j(S_s)-\mu f_j\). Conditional on \(\mathcal F_s\), the expected value of \(X_{s+h}\) has absolute value at most \(\alpha^h\), by contraction of the logging transition. Thus \(|\E X_s X_{s+h}|\le\alpha^h\) and the average of the first \(n\) such scores has second moment at most \(2H/n\). By Lemma~\ref{lem:window} and \((u+v)^2\le 2u^2+2v^2\),
\[
 \E(\widehat m_j-\mu f_j)^2
   \le (2\lambda^{j+1}+4H)/n\le4H\lambda^{j+1}/n .
\]
Compare the first \(a+1\) inputs of each order-\(a\) fit to the constant \(\theta-1/2\). Equation~\eqref{eq:prefix} at dimension zero gives
\[
      |Z_a-\theta|\le A^a(\rho+D_a),\qquad
      D_a=\max_{0\le j\le a}|\widehat m_j-\mu f_j|,\qquad
      \E(A^aD_a)^2\le 4H E_0 E_a/6.
\]
The last inequality sums the geometric series. Put \(Q=A^{2b}\rho\). Then
\[
       A^a\rho\le Q+E_a/2.
\]
Indeed \(Q\) suffices through \(a=2b\). For \(a>2b\) use \(E_a/E_b=(A^2\lambda)^{a-b}\ge2A^a\). This is the step that keeps the bound uniform over all the higher orders.

Set \(R=16H E_0+Q\), and take \(t\ge2R\). Put \(c=t-2E_0-Q\ge0\). At each order the probability of \(|Z_a-\theta|>E_a+Q+c\) is at most
\[
    \pr\{A^aD_a>(E_a+c)/2\}
      \le \frac{R E_a}{6(E_a+c)^2}.
\]
Taking the suffix from zero and telescoping as in \eqref{eq:weak-tail} gives error probability at most \(R/[3(E_0+c)]\le 2R/(3t)\). The bound holds after conditioning on every past event of positive probability. Only the invariant law enters \eqref{eq:forecast-bias}, so shifting the start does not change that condition. The same median calculation bounds mean squared error by \(14R^2\). Since \(n\ge T/18\), we have \(E_0\le15\sqrt{\lambda/T}\), proving \eqref{eq:density-point}.

\paragraph{Lower bounds.}

For a first lower bound use one state, the coin logger and the always-offer target from Theorem~\ref{thm:honest}. Compare fair rewards to rewards of mean \(1/2+u\) on offers only, with \(u=\min(1,\sqrt{\lambda/T})/16\). Both models have \(C=1\). Relative entropy toward the fair model is at most \(4Tu^2/\lambda\), by the Bernoulli chi-square bound. Hence total variation is below \(1/6\). The coverage argument gives expected length at least \(u/6\).

Suppose now \(q_C>0\). In each model in Lemma~\ref{lem:marks} keep the same \(P\) but set \(p=q_C\) in \eqref{eq:modes}, so \(\nu=(1-q_C)\pi+q_C e_0\). We can take \(\kappa=\kappa_0q_C\) in \eqref{eq:markseries} for \(\kappa_0>0\) independent of \(C\). Indeed every prescribed transient coefficient \(c_i\) is proportional to \(\kappa_0 q_C\), so \(c_i/p\) is bounded by a fixed multiple of \(\kappa_0\). The constant coefficient changes by at most a fixed multiple of \(\kappa_0\) too. The explicit formula after \eqref{eq:modes} now shows that choosing \(\kappa_0\) small keeps \(0<a_i<\min_j P_{ij}\) throughout. This suffices for the subkernels for every \(\nu\).

Write \(\delta=1/\lambda\). The logging matrix \(B=\delta P+(1-\delta)\one\nu\) has contraction at most \(\delta\alpha\) and stationary law
\[
         \mu=(1-\delta)\sum_{i\ge0}\delta^i\nu P^i\ \ge\ (1-q_C)\pi .
\]
We start each model at this law. With \(n=b+K\), choose \(v\) by \eqref{eq:signal} for the present \(\kappa\).

Couple the actions through the first pause or the end of the log. Before the pause use common uniforms for rewards given the hidden marks in the two chains. Their mismatch probability per offer is at most \(v\), and the expected number of initial offers is at most \(\delta/(1-\delta)\le1\). The pause reward is the same fair coin. After this pause the logs restart fresh, independently of the preceding observations. Conditional on the pause time the remaining length is at most \(T\), so the fresh-log entropy bound from Theorem~\ref{thm:honest} gives total variation at most \(\sqrt{1/72}\) for the suffix. The total is at most \(1/100+\sqrt{1/72}<1/6\).

The gap is at least \(v\kappa(H/2)^n\), which is at least a positive multiple of the inner minimum in \eqref{eq:density} with constants depending only on \(b,K,\alpha\). As before a sixth of this gap lower bounds expected length. Take the larger of the two lower bounds. For \(K=b\), any estimate of worst-case root mean square error \(r>0\) gives a valid interval of radius \(2r\) by Markov's inequality. This also proves the risk converse, using arbitrarily small positive radii if the risk is zero.
\end{proof}

For fixed \(C>1\) and sufficiently large \(T\), the second term in \eqref{eq:signal} is the smaller one. Thus even under stationary overlap the lower bound retains the full power \(H^{b+K}\) of Theorem~\ref{thm:honest}, with constants depending only on \(K\). The threshold can now depend on \(C\).

At \(C=1\), averaging rewards with only current-action weights suffices in every dimension. Can an interval enjoy this gain without knowing the cap? If coverage is required at \(C=2\), take \(b=0\) in the second lower bound. Its first model has a single state and hence \(C=1\). On some such model expected length must still be at least a constant times \(\min\{1,\sqrt{\lambda^{K+1}/T}\}\). The interval for \(C=2\) attains this order on the one-state class. For \(K\ge1\) this can exceed the \(C=1\) rate by an arbitrarily large factor as \(\lambda\) grows. In contrast the point estimate enjoys the \(C=1\) rate on this same process, without knowing \(C\).

\section{When memory sets the scale}\label{sec:near}

If \(\lambda\) is near one, using consecutive forecasts can be very inefficient. Separating the forecasts reduces the coefficient budget. The cost is a longer product of ratios and more dependence from overlap.

\begin{corollary}[Spacing for a nearby policy]\label{cor:near}
Let \(1\le\lambda\le2\), \(0<\eps<1/2\) and \(r=\lceil\min\{H,1/\log\lambda\}\rceil\), interpreting \(1/0\) as infinity here. A single estimate independent of \(b\) attains accuracy \(\eps\) for \(d(P,g)\le b\) whenever
\[
 T\ge C_b\,r(H/r)^{4b}\lambda^{2b+1}/\eps^2,
 \qquad C_b=96(2b+1)4^{4b}\mathrm e^{2b}.
\]
For \(1\le\lambda\le1+1/H\) and fixed \(b\ge1\) the resulting order \(H/\eps^2\) is necessary for \(0<\eps\le1/4\), even with the state recorded and the logger following the target.
\end{corollary}
\begin{proof}
Take \(K=\lfloor T/(4r)\rfloor\), \(n=T-2Kr\). Then \(r\le2H\), \(\lambda^r\le\mathrm e\lambda\) and \(\alpha^{-r}\ge1+r/H\), so \(A_r\le1+2H/r\le4H/r\). Also \(M\le\mathrm e\lambda\) and \(c_{2b}\le(2b+1)r\). The proposed threshold ensures \(K\ge b\), \(n\ge T/2\), \(2E_b\le\eps\). Apply Theorem~\ref{thm:adapt}. In the stated near range \(r=\lceil H\rceil\).

For necessity take two states \(0,1\), fully observed, with reward equal to state. From an identical initial state, independently of actions, refresh the state with probability \(1-\alpha\), drawing a Bernoulli variable of mean \((1+x)/2\) in one model and \((1-x)/2\) in the other. The values differ by \(x\). Even revealing refresh times, each step has relative entropy at most \(4x^2(1-\alpha)/(1-x^2)\) by the Bernoulli chi-squared bound. For \(2\eps<x<1\), testing as before gives \(T\ge(1-x^2)H/(18x^2)\). Let \(x\downarrow2\eps\).
\end{proof}

For \(b=0\), only the first moment is needed, at every \(\lambda\). The factor \(r\) in Corollary~\ref{cor:near} can then be removed by using \(c_0=1\) directly in Theorem~\ref{thm:adapt}.

\begin{proposition}[An intermediate lower bound]\label{prop:slow}
For \(1+1/H<\lambda\le2\), put \(h=\lambda-1\). Uniform accuracy over \(d(P,g)\le b\) requires, for all sufficiently small \(\eps>0\) depending on \(b,\alpha,\lambda\),
\[
        T\ge\frac{h(hH)^{4b}}{20000}
               \left(\frac{2}{15}\right)^{2b+1}\frac1{\eps^2}.
\]
\end{proposition}
\begin{proof}
Use the two \((b+1)\)-state shops of Section~\ref{sec:shops} with a constant observation, \(H_0=hH>1\), \(\alpha_0=1-1/H_0\) and \(\delta=1/2\). Add an idle action that preserves the state and gives an independent fair binary reward. For offer, pause and idle, the logger draws independently at each step with probabilities \((h/2,h/2,1-h)\) and the target uses \((h,0,1-h)\). The cost is \(2h+1-h=\lambda\). The target retains the active chain's stationary law and has row distance at most \(1-h(1-\alpha_0)=\alpha\). Choose the signal for accuracy \(\eps/h\) in the active shops. Idling scales the value gap by \(h\), giving separation \(3\eps\).

Given the positions of the \(m\) nonidle actions, generate the observed log from the fair-coin log of length \(m\). Multiply each recorded action probability by \(h\), replacing \(1/2\) by \(h/2\), and insert the idle rows with recorded probability \(1-h\) and independent fair rewards. This transformation is common to both shops, so data processing gives the same upper bound on conditional relative entropy as for the fair-coin log, zero when \(m=0\). The positions have a common law with \(\E m=hT\). By the chain rule and the testing bounds of Section~\ref{sec:shops},
\[
  \frac29\le 81 hT (\eps/h)^2\,\mathrm e^4 H_0^{-4b}(15/2)^{2b+1},
\]
which yields the claim.
\end{proof}

Here \(r\) is comparable to \(1/h\). The upper and lower bounds can differ by a factor of order \(h^{-2}\) for fixed \(b\). They leave a genuine interpolation question.

\subsection{When the dimension bound is expensive}

For \(\lambda\ge2\) one can always use a single window \(\tfrac12+\widehat m_k\) at unit spacing with \(n=T-k\). If \(\alpha^k\le\eps/2\), the bias relative to the empirical comparison law satisfies \(|m_k-\pi g|\le\eps/2\) by contraction. Thus \(T\ge k+12\lambda^{k+1}/\eps^2\) suffices by Lemma~\ref{lem:window}, with no dimension bound. This is the truncation argument of \cite{hu}. A pair of counters gives a converse for a range of shorter lengths.

\begin{proposition}[A periodic alternative]\label{prop:counter}
Let \(s\ge2\), \(1\le k\le2s-3\), \(\lambda\ge2\), and \(p=\max\{1,k-s+2\}\). For \(0<\eps\le\alpha^k/(96p)\), uniform accuracy over models with at most \(s\) states requires
\[
                  T\ge\frac{\lambda^{k+1}}{10^4 p^2\eps^2}.
\]
\end{proposition}
\begin{proof}
As in the hidden counter of \cite{hu,csgrowing}, a pause resets to zero and an offer increments the hidden counter with probability \(\alpha\), resetting it otherwise. Start at zero, let the logger offer independently with probability \(\delta=1/\lambda\) and always offer under the target. Rewards are independent fair coins given the counter path, except on offers at special levels where the mean is \(1/2+v\), \(0<v\le1/32\).

Set \(a=\min(k,s-1)\), so \(k=a-1+p\) and \(1\le p\le a\). Only level \(a-1\) is special in the first model. In the second the special levels are \(a-1,a-1+p,a-1+2p,\ldots\). Merge all levels \(\ge a\) in the first model, and reduce levels from \(a-p\) onward modulo \(p\) within \(\{a-p,\ldots,a-1\}\) in the second. The models use at most \(s\) states and have a common reset of probability \(1-\alpha\) in each row. The unrestricted target counter has stationary mass \((1-\alpha)\alpha^i\) at \(i\), so the value gap is
\[
                   v(1-\alpha)\alpha^k/(1-\alpha^p)\ge v\alpha^k/p .
\]

In a block of \(m\) offers, let \(f,f'\) be the two reward laws. Conditional on the common unrestricted counter path, the likelihood ratio multiplies \(1\pm2v\) at the extra special times \(u\), namely those with levels \(k,k+p,\ldots\). Write \(G=(1+2v)/(1-2v)\). Each such time is at least \(k+1\). Telescoping the product bounds its distance from one by the sum of \(2vG^{u-k-1}\) over extra times.

Average this bound given the observed rewards under the first model. To be extra at \(u\), the preceding \(k\) increments must all succeed. Conditional on the rewards strictly before \(u-k\), this has probability \(\alpha^k\). On any path, visits to \(a-1\) are separated by at least \(a\) steps. Since \(k\le2a-1\), at most \(2+m-u\) rewards from \(u-k\) through \(m\) can be biased. The ratio of the largest and smallest likelihoods of that suffix across paths is at most \(G^{2+m-u}\). Thus
\[
    |f'/f-1|\le 2v\alpha^k(m-k)G^{m-k+1}\quad(m>k),
\]
and the laws agree when \(m\le k\). Bounding relative entropy by chi-squared divergence and averaging over the geometric block gives at most
\[
 4v^2\alpha^{2k}G^2\delta^k\sum_{i\ge1} i^2(G^2\delta)^i
 \le240\,v^2\alpha^{2k}\delta^{k+1}.
\]
Here \(G^2\le(17/15)^2\), \(\delta\le1/2\), and \(\sum i^2 z^i=z(1+z)/(1-z)^3\). Choose \(v=3p\eps/\alpha^k\) and apply the block testing argument of Section~\ref{sec:shops}.
\end{proof}

The periodic return allows nearly \(2s\) offers to matter in an \(s\)-state model. The accuracy conditions for the truncation upper bound and the periodic lower bound use different multiples of \(\alpha^k\). Comparing them does not give a uniform sharp crossover as \(s\) grows.
\section{How much do repeated observations buy?}\label{sec:labels}

A scalar forecast discards most of the observed trajectory. If the number \(s\) of joint states is bounded, observed labels allow stronger worst-case bounds. Here \(q=|o(\mathcal S)|\) is the size of the image of the observation map, including labels absent from the realized log. For \(0<\rho\le1\), write \(N_\rho\) for the number of labels appearing at least \(\rho T\) times in the log. Define
\[
                       L=2s+1-q-q',\qquad 1\le q'\le q\le s .
\]
When \(s=q\) and every label is frequent, \(L=1\). When every state has the same label, \(L=2s-1\). The two subtractions have different origins. The \(q\) labels give independent terminal tests. The \(q'\) frequent labels give well-scaled initial rows. At \(q'=q\) a word with \(L\) steps shows \(L+1=2(s-q+1)\) labels, which is the length that Gilbert \cite{gilbert} found for exact laws.

\begin{theorem}[Observed labels]\label{thm:labels}
Let \(\lambda\ge2\), and suppose \(|\mathcal S|\le s\).
\begin{enumerate}[label=(\alph*)]
\item There is a measurable estimator \(V\) independent of \(q,q',\eps\) such that
\begin{equation}\label{eq:joint}
 \pr(N_\rho\ge q'\ \text{and}\ |V-\theta|>\eps)\le 1/3
       \quad\text{if}\quad T\ge C\lambda^L/\eps^2 .
\end{equation}
The constant depends only on \(s,\alpha,\rho\). This bounds a joint event. It gives no conditional guarantee for a rare frequency event.
\item Consider the class with image size \(q\) and \(q'\) specified labels \(z\) satisfying
\begin{equation}\label{eq:seen}
  \pr(O_0=z)\ge1/(4q),\qquad
  \pr(O_{t+1}=z\mid\mathcal F_t)\ge1/(4q)\quad\text{a.s.}
\end{equation}
for every \(0\le t<T\). The conditioning precedes the action. For \(0<\eps\le c\), the minimax trajectory length for unconditional accuracy is between \(c\lambda^L/\eps^2\) and \(C'\lambda^L/\eps^2\), for positive constants depending only on \(s,\alpha\). The lower bound uses two actions and an independent logging coin.
\end{enumerate}
\end{theorem}

We use weighted words as in probabilistic automata \cite{schutz,cp,tzeng1992} and \cite[Proposition~3.1]{kiefer}. Two models with \(s\) states that agree on all words of length at most \(2s-1\) agree on every word \cite[Theorem~2.3]{kiefernotes}. The saving from labels is classical too. For \(q\ge2\), Gilbert \cite{gilbert} shows that the law of a stationary function with \(q\) values of an irreducible aperiodic chain with \(s\) states is determined by the probabilities of sequences of length at most \(2(s-q+1)\), and that this length is attained. With one label the observation sequence is constant, but the reward bits in our words can still vary. Three things are added here. Small errors in the words propagate with a constant that does not depend on the conditioning of either model. Only the \(q'\) labels that are seen often enough count at the start of a word. The resulting power \(\lambda^L\) is necessary for one log. Related questions about finite observations arise in the identifiability of hidden Markov models \cite{allman} and continuous-time generators from count windows \cite{tripodo2026}, in off-policy evaluation in latent MDPs \cite[Lemma 4.2]{kwon2024}, and in a different experiment with anonymous state audits \cite{csaudit}. In the present experiment, one deterministic map is observed at every step.

\subsection{A quantitative word bound}

A word of length \(k\) is \((o_0,y_1,o_1,\ldots,y_k,o_k)\), with labels \(o_i\) and bits \(y_i\). Put \(Y^{(1)}=Y\), \(Y^{(0)}=1-Y\). Under the target starting from \(\nu\), let
\[
 p(w)=\E_{\nu,\tau}\left[\one\{O_{0:k}=o_{0:k}\}
                              \prod_{j=1}^k Y_{j-1}^{(y_j)}\right].
\]
For \(k=0\) this is the initial label probability. Equivalently, each reward is the success probability of an auxiliary Bernoulli draw, with independent auxiliary randomness conditional on the trajectory.

\begin{lemma}[Short words]\label{lem:words}
Take two processes of at most \(s\) states, arbitrary initial laws, and common target. In the first process there are \(q\) labels, of which \(q'\ge1\) have initial probability at least \(\beta>0\). If \(|p(w)-p'(w)|\le\eta\) for all lengths at most \(L\), then it is at most \(C\eta\) for all lengths at most \(2s-1\), for \(C=C(s,\beta)\). Contraction is unnecessary.
\end{lemma}
\begin{proof}
Work on the disjoint union of the state sets, of size \(N\le2s\). If a frequent label in the first model is absent from the second, \(\eta\ge\beta\) and the assertion follows from \(p,p'\in[0,1]\). Otherwise \(N\ge q+q'\). Constants \(C\) below may increase by factors depending only on \(s,\beta\).

For each label \(o\), let \(v_o\) be the row of the two initial laws side by side, restricted to states showing \(o\) and zero elsewhere. Let \(f_o\) be the column supported on these states with entries \(+1\) in the first model and \(-1\) in the second. The matrix for a letter \((o,y,o')\) has entries
\[
    A_{ij}=\E_{\tau}[Y^{(y)}\one\{S_{t+1}=j\}\mid S_t=i]
\]
within a model when \(i,j\) show \(o,o'\), respectively, and zero otherwise. Here the expectation uses the one-step kernel, even at states of zero probability. Thus \(p(w)-p'(w)=v_{o_0}A_1\cdots A_k f_{o_k}\).

Let \(\mathcal F_i^*\) be all forward rows \(v_o A_1\cdots A_j\) for \(0\le j\le i\), and \(\mathcal B_i^*\) the corresponding backward columns \(A_1\cdots A_j f_o\). Incompatible products are zero. All matrices and vectors used up to length \(2s-1\) have Euclidean norms bounded by \(C\).

\paragraph{Bases.}
Start a forward list \(p_1,\ldots,p_{q'}\) with the rows of the \(q'\) frequent labels. Write \(P_l\) for the span through index \(l\), \(P_0=\{0\}\). At \(l=q'+i\), \(i\ge1\), choose \(p_l\in\mathcal F_i^*\) farthest from \(P_{l-1}\), stopping at zero distance or a full basis. For each chosen row write \(p_l=x_l+\zeta_l e_l\), with \(x_l\) its orthogonal projection on \(P_{l-1}\) and \(e_l\) a unit residual direction. The first rows are orthogonal with lengths in \([1/C,C]\).

For every \(u\in\mathcal F_{2s-1}^*\) and chosen \(l\),
\begin{equation}\label{eq:greedy}
       \operatorname{dist}(u,P_{l-1})\le C\zeta_l .
\end{equation}
To prove this, induct first on \(l\), the initial indices being immediate. Given the bounds at indices \(a<l\), the projection of any such \(u\) on \(P_{l-1}\) has bounded coefficients in the earlier rows. Indeed solve backwards in directions \(e_a\). The diagonal entry is \(\zeta_a\), and \(|\langle u,e_a\rangle|\) and \(|\langle p_j,e_a\rangle|\) for \(a<j<l\) are at most \(C\zeta_a\) by the previous bounds. There are at most \(2s\) eliminations.

Now at \(l=q'+i\), induct on length. Up to \(i\) letters the assertion holds by choice. Write a longer row as \(u=u'A\), and its predecessor as \(u'=\sum_{a<l} c_a p_a+w\) by projection. The coefficients are bounded as just shown, and \(\|w\|\le C\zeta_l\) by the length induction. Each \(p_a A\) has at most \(i\) letters, hence distance at most \(\zeta_l\) from \(P_{l-1}\). This proves \eqref{eq:greedy}. At a zero stopping distance the same argument with residual zero proves spanning. All rows therefore expand with bounded coefficients. Also \(\zeta_j\le C\zeta_l\) for \(j\ge l\).

Apply the same construction backwards, starting with the \(q\) columns \(f_o\) of labels of the first model. Denote the resulting objects by primes. In particular \(p'_j\) has length at most \((j-q)_+\), just as \(p_l\) has length at most \((l-q')_+\).

\paragraph{Products of residuals.}
We claim that
\[
  (l-q')_++(j-q)_+\ge N+1-q-q'
               \quad\Longrightarrow\quad \zeta_l\zeta'_j\le C\eta .
\]
It suffices to treat \(l\ge q'\), \(j\ge q\), \(l+j=N+1\). Indeed replace smaller initial indices by \(q'\) or \(q\), using comparable initial lengths. If necessary reduce the indices to that sum, using the bounds on later residuals. In the boundary case the two spans have a common unit vector \(z\) since their dimensions sum to \(N+1\). The coefficients in \(z=\sum_{a\le l}c_a p_a\) are bounded by \(C/\zeta_l\). To see this, solve backwards as before using \(|\langle z,e_a\rangle|\le1\) and \(\zeta_l\le C\zeta_a\). The backward expansion through \(j\) has coefficients at most \(C/\zeta'_j\). Expanding \(\langle z,z\rangle=1\) with the two lists, every inner product is zero or a word difference of length at most \(N+1-q-q'\le L\). Thus \(1\le C\eta/(\zeta_l\zeta'_j)\).

\paragraph{All pairs.}
Induct on \(l+j\) to bound \(|\langle p_l,p'_j\rangle|\) by \(C\eta\). Combined lengths at most \(L\) are covered by hypothesis. For longer pairs write
\[
 \langle p_l,p'_j\rangle
 =\langle x_l,p'_j\rangle+\langle p_l,x'_j\rangle-\langle x_l,x'_j\rangle
     +\zeta_l\zeta'_j\langle e_l,e'_j\rangle .
\]
Use bounded projection coefficients and the induction for the first three terms, and the residual product bound for the last. Finally expand a forward row and a terminal column to obtain the desired word bound.
\end{proof}
\subsection{Estimation and frequency}

\begin{proof}[Proof of Theorem~\ref{thm:labels}(a) and the upper bound in (b)]
Take \(n=T-(2s-1)\), so that even the last label in the longest word is recorded. When \(n\le0\) return \(1/2\). Otherwise let \(\nu\) again be the empirical state distribution at the first \(n\) starts. For every word of length \(k\le2s-1\), estimate \(p(w)\) by
\[
 \widehat p(w)=\frac1n\sum_{t=0}^{n-1}
    \one\{O_{t:t+k}=o_{0:k}\}
    \prod_{j=1}^k R_{t+j-1}Y_{t+j-1}^{(y_j)}.
\]
Length zero is exact. For other lengths the backward conditioning in Lemma~\ref{lem:window} gives the one-start conditional word mean. The individual residual second moments are at most \(\lambda^k\). Residuals \(k\) or more steps apart are uncorrelated. Thus \(\E[(\widehat p(w)-p(w))^2]\le 2k\lambda^k/n\). Only words over the true image of at most \(s\) labels can have nonzero errors. By a union bound there is a constant \(D=D(s)>0\) for which, except with probability at most \(1/6\),
\begin{equation}\label{eq:allwords}
  \max_{k\le2s-1,\ |w|=k}\sqrt{n/\lambda^k}\,|\widehat p(w)-p(w)|\le D .
\end{equation}

Use a countable dense subset of all scaled word vectors \((\sqrt{n/\lambda^k}\,p'(w))_w\) from admissible target processes of at most \(s\) states and arbitrary initial laws. Attach a corresponding stationary value to each vector. These vectors lie in a finite-dimensional Euclidean space. Choose the first vector within strict maximum distance \(2D\) of the scaled data and report its attached value, with an arbitrary fixed default in \([0,1]\) if none qualifies. This countable selection is measurable. We claim no efficient model-fitting algorithm for these words.

On \eqref{eq:allwords} the true vector ensures that the search succeeds. For all words of length at most \(L\) the discrepancy between true and selected models is then at most \(3D\sqrt{\lambda^L/n}\). If \(N_\rho\ge q'\) and \(T\ge4s/\rho\), at least \(q'\) labels have \(\nu\)-mass at least \(\rho/2\). Lemma~\ref{lem:words} extends the discrepancy bound to all lengths at most \(2s-1\) up to a constant. Summing word probabilities with final bit one at length \(k+1\) gives \(1/2+\nu P^k g\), since all preceding bits sum out. Only labels in the union of the two model images contribute, at most \(2s\) labels. Apply the pair identity following Lemma~\ref{lem:cert} at spacing one and dimension bound \(s-1\). We get
\[
                    |V-\theta|\le C(s,\alpha,\rho)\sqrt{\lambda^L/n}.
\]
Taking the length constant sufficiently large gives failure probability at most \(1/6\) for the joint event, proving (a). Errors greater than one are impossible.

For (b), take \(\rho=1/(8q)\). For a specified label, subtract the mean from its initial indicator and the conditional mean given \(\mathcal F_{t-1}\) from each later indicator. The sum of these martingale differences has second moment at most \(T\). Under \eqref{eq:seen} the sum of subtracted means is at least \(T/(4q)\). Thus the chance of missing any of the \(q'\) required frequencies is at most \(64q^3/T\), at most \(1/6\) when \(T\ge384q^3\). Increase the length constant to cover this condition, taking a maximum over \(q\le s\). The two failure probabilities sum to at most \(1/3\). The same proof with \(s\) in place of \(q\) in the probability floor and frequency threshold gives one estimator that need not know \(q\), the specified labels or \(\eps\).
\end{proof}

\subsection{A shop at the end of a route}

\begin{proof}[Proof of Theorem~\ref{thm:labels}(b), lower bound]
Put \(h=s-q+1\), \(n=2h-1\), \(r=q-q'\), so \(n+r=L\). Use \(q\) places as labels. One place, the shop, has \(h\) hidden customer kinds. Each other place has a single state. Start uniformly on the first \(q'\) places, with the shop last among all \(q\) places. Denote this starting law on places by \(p\). Upon entering the shop draw a fresh kind. The target always offers and the log offers independently with probability \(\delta=1/\lambda\).

A pause resets to \(p\). An offer follows a route with probability \(\alpha\), otherwise it resets to \(p\). From any starting place the route leads to the first place beyond the initial \(q'\), then proceeds in order until the shop, which stays put. If \(r=0\) the route goes directly to the shop from every place. Thus a shop visit needs at least \(r\) consecutive offers when \(r>0\). The place process alone has the same law under both models. Every specified starting label satisfies \eqref{eq:seen}, since a pause has probability at least \(1/2\).

For a shop offer the probability that the next place is still the shop is
\(\sigma=\alpha+(1-\alpha)p(\text{shop})\). Give each kind a refusal probability \(x_i\le\alpha\). On refusal the customer stays, with total probability \(x_i\). With probability \(\sigma-x_i\) a fresh customer replaces it in the shop. With the remaining probability the process leaves for an outside place according to the reset rule. This can be implemented by refusing only on the route branch, with conditional probability \(x_i/\alpha\). All resets draw fresh kinds in the shop. The target transition rows therefore contain a common mass \(1-\alpha\), including the full state on reset. The reward is a fair coin except when a shop offer leads to a fresh customer in the shop, when the mean is \(1/2+v\).

Use the two parity laws of Section~\ref{sec:shops} with \(h\) kinds each and \(x_i=\alpha(i+1)/(2h)\), \(0\le i\le 2h-1\). The stationary place law has shop mass \(\pi_*>0\), since from a starting place the route reaches the shop with positive probability. In stationarity the shop mass on kind \(i\) equals \(x_i\) times that same mass plus a common fresh inflow times its fresh probability \(w_i\). Hence the conditional kind weights are proportional to \(w_i/(1-x_i)\). The stationary rate at which an offer in the shop leads to a fresh customer there is
\[
      \pi_*\left[\left(\sum_i \frac{w_i}{1-x_i}\right)^{-1}-(1-\sigma)\right].
\]
By the same finite difference as \eqref{eq:samemoments}, evaluated at one, the sums in parentheses differ strictly. Thus the target value gap is \(vG\) with \(G>0\) depending only on the fixed model parameters \(s,\alpha,q,q'\).

To bound information, reveal also \(O_T\) and condition on all places and actions. Partition the steps into maximal segments of consecutive offers from the shop back to itself. Each such segment starts fresh, including after a pause in the shop. These segments are independent given the places and actions, because exits and pauses draw no information from the current kind and fresh draws are independent. Other rewards are independent fair coins. Within a segment the refusal probabilities are \(x_i/\sigma\). The first \(n-1\) moments of these probabilities agree between the two models, by the common scaling. The two conditional reward laws of a segment of length \(m<n\) coincide by renewal.

For \(m\ge n\), each density relative to fair coins is a mixture of products of factors in \([1-2v,1+2v]\). The distance of either density from one is at most \(2vm(1+2v)^{m-1}\), by telescoping. As in Section~\ref{sec:shops}, the conditional relative entropy is at most
\[
       16v^2 m^2 \left((1+2v)^2/(1-2v)\right)^m .
\]
For a specified start of a segment of length \(m\), the log must make \(r+m\) consecutive offers, with probability at most \(\delta^{r+m}\). For \(v\le1/32\) the geometric base after multiplication by \(\delta\) is less than \(2/3\). Summing over starts and lengths bounds total relative entropy by \(C(s)Tv^2\delta^{r+n}\). Choose \(v=3\eps/G\) and use the same two-point test as before. Taking the minimum of the resulting positive constants over the finitely many \(q,q'\) proves the claim.
\end{proof}

The bound uses repeated labels from a single deterministic map. Seeing an independent audit on a random subset of steps, recording a fitted latent score, and discarding a label whenever an action is unlogged each define different experiments.
\section{Scope and related results}\label{sec:scope}

\paragraph{Which probabilities are available?}
An evaluator with the actual propensities can change the conditional action law even when the logger used hidden information. Without these numbers, the same moment equations need justification. When the Markov state is fully observed, stationary and marginalized importance weighting avoid the exponential cost of a long horizon by estimating ratios of state frequencies~\cite{liu2018,xie2019,yin2020,kallus}. For one trajectory, Mehrabi and Wager \cite{mehrabi} show how the tail of the stationary ratio sets the rate. Minimax or instance-dependent bounds are known for evaluation with linear function approximation \cite{duan2020}, for learning a policy in a tabular model \cite{li2024} and for linear functionals of a one-stage treatment problem \cite{mou2022}. Under partial observability, Tennenholtz, Shalit and Mannor \cite{tennenholtz} identify the value when the logger sees the hidden state, by inverting matrices of observed conditional probabilities. Spectral and proximal approaches use observable proxies, rank conditions, bridge functions or other structure to obtain identification and rates in their respective models \cite{nair,bennett2024,shi2022,uehara2023,zhangjiang2024,kuang2025}. Only Theorem~\ref{thm:density} requires a stationary log and a bound on the ratio of target and logging stationary masses. The other results require no time-homogeneous logging matrix.

\paragraph{Which notion of dimension?}
A state model can be useful for evaluating one policy without being identifiable. The space in Definition~\ref{def:rank} records all starting states but only one sequence of expected rewards for each. The classical input--output realization problem \cite{ho,cp} asks for a system generating the data. Realization from output tensors \cite{ohta}, average-reward optimization and online learning in predictive representations \cite{grinberg,zhan2023}, and one-step prediction of a hidden Markov or renewal process under logarithmic loss \cite{han} retain different information. A low rank across past--future cuts need not bound classical realization size \cite{tripodo2026rank}. Our argument requires no converse from such a cut rank to a number of hidden states. The finite-time computation of a limiting value of a linear system by annihilating its transient modes has a close precedent in consensus algorithms \cite{yuan}. Yuan et al.\ \cite[Section IV]{yuanuncertain} also treat uncertainty in the observed sequence. Sarkar, Rakhlin and Dahleh \cite[Theorem 5.2]{sarkar} give a data-dependent choice of Hankel size for learning linear system dynamics. The challenge here is that only noisy action-weighted forecasts are available, and higher indices can cost exponentially more to estimate.

\paragraph{Why a single continuing experiment?}
A homogeneous target and time-independent reward kernel produce powers of one matrix. For a sequence of changing kernels, a bound on states \emph{per stage} does not supply this recurrence. The distinctions between memoryless and history-dependent logging and evaluation in episodic problems are studied in \cite{zhangjiang2025}. In particular, Jajoo \cite[Theorem 4.1]{jajoo2026} gives an exponential horizon lower bound with at most two latent states per stage. See also Luo et al.\ \cite{luo2026}. Those results concern finite-horizon values from repeated trajectories. The bounds here apply to the long-run mean of one homogeneous target.

\paragraph{Limitations.}
Neither the estimator of Theorem~\ref{thm:main}(a) nor the five-block estimator of Corollary~\ref{cor:mse} needs the dimension. Both use supplied bounds on action cost and contraction. The interval of Theorem~\ref{thm:honest} also needs the cap \(K\). Theorem~\ref{thm:density} holds at a fixed contraction bound. As \(\alpha\) tends to one, the factor in \eqref{eq:density-point} may be large even when the invariant forecasts are constant, and the sharp dependence on memory uniformly down to \(C=1\) is not determined here. The factor in Proposition~\ref{prop:sharp} is exact for errors measured in the maximum norm, which leaves room for procedures that use the covariance of the estimated moments. The label estimator in Theorem~\ref{thm:labels} is existential. Obtaining the label-dependent power of \(\lambda\) with an efficient algorithm, while still adapting to the scalar forecast dimension, would combine the two uses of a log.

\paragraph{Formal verification.}
The Lean~4 proofs cover the bounds for estimation and honest intervals, adaptation to forecast dimension and stationary overlap, and the results for observed labels. In Lemma~\ref{lem:cert} the same polynomial removes the transient part for every initial law and shift. The coefficient representation is proved for one law and finitely many shifts at a time.

For \eqref{eq:honest-lower} the formal proof starts both logging chains in stationarity and compares their laws with those of fresh logs by induction on the length. It gives the two-model bound for every \(T\ge1\) and proves the existence of a threshold \(T_0\) for the long-log rate \(c_KR_{b,K}(T)\). The minimization of the constants over \(b\), the explicit formula for \(T_0\) and the computational cost estimates are derived in the text.

\paragraph{Research and writing disclosure.}
Claude Opus 5.6, GPT 6.3 Astra, and Gemini 4 Neon contributed substantially to the literature search, formulation of the results, proofs, examples, Lean formalization, computational checks and drafting of this paper.

\end{document}